\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{alltt,lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem,needspace}
\usepackage[hidelinks,bookmarksnumbered=true,
  pdftitle={Nonoscillation of subgradient trajectories in polynomially bounded o-minimal structures},
  pdfauthor={Antonio Silveti-Falls},
  pdfkeywords={subgradient dynamical system, nonoscillation, Clarke subdifferential, conservative field, o-minimal structure},
  pdfsubject={Clarke subgradient flows, conservative fields and analytic gradient trajectories}]{hyperref}
\usepackage[open,openlevel=1]{bookmark}
\makeatletter
\newcommand{\resultbookmark}[1]{\bookmark[dest=\@currentHref,level=2]{#1}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}{Lemma}
\theoremstyle{definition}
\newtheorem*{exmp}{Example}
\theoremstyle{remark}
\newtheorem*{rem}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\pr}{\operatorname{proj}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\I}{\mathcal I}
\newcommand{\OT}{\mathcal T}
\setlist{itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{tildewide}{0303}
  \pdfglyphtounicode{vextendsingle}{007C}
\fi

\begin{document}

\begin{center}
{\LARGE Nonoscillation of subgradient trajectories\\[3pt]
in polynomially bounded o-minimal structures\par}
\medskip
{\itshape Project conceived and directed by Antonio Silveti-Falls\par}
\smallskip
{\small Several AI models developed the mathematical arguments,\\
formalized the proofs in Lean, and wrote the manuscript.\par}
\end{center}

\noindent\textbf{Abstract}\quad
Let $f$ be a locally Lipschitz function on an open subset of $\R^n$, definable in a polynomially bounded o-minimal expansion of the real field. We prove that every solution of $\dot x\in-\partial^C f(x)$ meets each definable set in finitely many connected components. Here $\partial^C f$ denotes the Clarke subdifferential. For $C^1$ functions this settles Kurdyka's nonoscillation conjecture~(F) in the polynomially bounded case. The result extends to convexified definable conservative fields with potential $f$. Both cases of the nonoscillation theorem are formalized in Lean~4. For each integer $k\ge2$ the trajectory splits, after removal of finitely many times, into finitely many $C^k$ gradient arcs on definable submanifolds. Its velocity has locally bounded variation and the unit tangent has finite total length on the nonconstant arcs. As an application, let $x:[0,+\infty)\to U$ be a gradient curve of a real analytic function on an open set $U$. If $x$ converges to a point of $U$, its image meets every subanalytic subset of $U$ in finitely many connected components.



\section{Introduction and main result}\label{statement}

Consider a function $f$ which is the maximum of a finite number of polynomials $f_1,\ldots,f_m$ on $\R^n$, and let $x$ be a solution of the subgradient dynamical system
\begin{equation*}\tag{G}\label{G}
                   \dot x(t)\in-\partial^C f(x(t))\quad\hbox{a.e.}
\end{equation*}
Can the set of times at which $f_i$ is active, i.e., $f_i(x(t))=f(x(t))$, have infinitely many connected components?

The finite length property of bounded subgradient curves (see \cite{BDL,BP}) does not settle this question. Indeed, a rectifiable curve admitting a limiting secant may still cross infinitely often a hyperplane containing this secant. Nor can one invoke directly the semialgebraicity of the data, since even for $f(u)=u^2/2$ the graph of the solution $u(t)=e^{-t}$ on $[0,+\infty)$ fails to be semialgebraic, although its image is the interval $(0,1]$. In the nonsmooth case one has in addition to take into account the possible lack of uniqueness.

\begin{exmp}
Let $f(u,v,w)=|u|-|v|+w^2/2$ and fix $a>0$. For \emph{any} $b>a$ the curve
\begin{equation}\label{departure}
 x(t)=\big((a-t)_+,(t-b)_+,e^{-t}\big),\qquad t\ge0,
\end{equation}
where $r_+=\max\{r,0\}$, is a solution of \eqref{G} issuing from $(a,0,1)$. Indeed
$\partial^C f(u,v,w)=\operatorname{Sign}(u)\times(-\operatorname{Sign}(v))\times\{w\}$,
with $\operatorname{Sign}(0)=[-1,1]$. Notice that the term $-|v|$ precludes Clarke regularity at $v=0$. In the family \eqref{departure} the solution reaches the $w$-axis at time $a$ and leaves it at any prescribed time $b>a$. Observe also that even the image of $x$ fails to be definable in any polynomially bounded structure. Its part contained in $\{v>0\}$ would otherwise yield the definability of $v\mapsto 1/w=e^{b+v}$ on the positive half-line.
\end{exmp}

In this paper we establish a nonoscillation property for subgradient curves. For $C^1$ functions this gives the polynomially bounded case of conjecture~(F) of Kurdyka \cite[p.~781]{K}. For a formulation in the nonsmooth case see Josz \cite[\S2]{Josz}.

The Lean~4 declarations
\texttt{clarke\_nonoscillation} and \texttt{conservative\_nonoscillation} prove both conclusions of Theorem~\ref{polymain}. Appendix~\ref{formal} gives the statements and proof dependencies, including those of Corollary~\ref{analytic}.

We endow $\R^n$, $n\ge1$, with its usual scalar product $\ip{\cdot}{\cdot}$ and norm $|\cdot|$. Unless otherwise specified, definability refers to a fixed polynomially bounded o-minimal expansion of the real field, with parameters. Thus for every definable $h:\R\to\R$ there exists an integer $N$ such that $|h(s)|\le s^N$ for all sufficiently large $s$. Important examples are provided by the semialgebraic and the globally subanalytic sets.

\Needspace{8\baselineskip}
Let $f:U\to\R$ be locally Lipschitz and definable, $U$ being an open definable subset of $\R^n$. The essential property of $\partial^C f$ for our purposes is a chain rule. This leads us to consider, following \cite{BP}, a locally bounded set-valued mapping $D:U\rightrightarrows\R^n$, with nonempty values and closed graph relative to $U\times\R^n$, satisfying for each absolutely continuous curve $\gamma$ in $U$ and almost all $t$
\begin{equation*}\tag{C}\label{chain}
          (f\circ\gamma)'(t)=\ip{v}{\dot\gamma(t)}
              \quad\text{for all }v\in D(\gamma(t)).
\end{equation*}
Such a mapping is called a \emph{conservative field} for $f$. The exceptional set in \eqref{chain} is independent of $v$. Solutions are understood to be locally absolutely continuous. Neither the interval of definition nor the trajectory is required to be bounded.

We consider one-sided ends of arbitrary subintervals of the time interval, including ends at infinity. A \emph{tail} is the intersection with a sufficiently small punctured one-sided neighborhood of the end. A property holds \emph{eventually} if it holds throughout some tail, and \emph{cofinally} if it holds somewhere in every tail. When attention is restricted to a set of times accumulating at the end, we intersect each tail with this set.

We say that a one-sided germ of a curve is \emph{stable} if, for every definable set $S$, the curve eventually lies in $S$ or eventually avoids $S$. Otherwise it is said to be \emph{unstable}.

\Needspace{17\baselineskip}
\begin{thm}[Nonoscillation of subgradient trajectories]\label{polymain}
\resultbookmark{Theorem \thethm\space (Nonoscillation of subgradient trajectories)}
Let $x:I\to U$ be a solution of \eqref{G} on an arbitrary interval $I$. Then for every definable subset $S$ of $\R^n$, the set $\{t\in I:x(t)\in S\}$ is a finite union of intervals and points. Equivalently, $x(I)\cap S$ has finitely many connected components.

More generally the same assertions hold for any solution of
\begin{equation*}\tag{D}\label{D}
             \dot x(t)\in-K(x(t))\quad\text{a.e.},\qquad K(q)=\co D(q),
\end{equation*}
where $D$ is a definable conservative field for $f$.
\end{thm}
\begin{proof}
We first reduce \eqref{G} to \eqref{D}. The mapping $\partial^C f$ is definable. Indeed, one takes the closure in $U\times\R^n$ of the graph of $\nabla f$ at differentiability points and then the convex hull of each fiber, using Carath\'eodory's theorem. For \eqref{chain}, apply \cite[Theorems~2--3]{BP} to the composition of $f$ with the projection onto a small closed cube in $U$ on which $f$ is Lipschitz. This globally Lipschitz function has the same Clarke subdifferential as $f$ in the interior of the cube. A countable covering by such interiors gives \eqref{chain}.

By Lemma~\ref{energy} the two assertions are equivalent. If the first one fails, the relative boundary in $I$ of some $x^{-1}(S)$ is infinite. Its points accumulate from one side at some $\tau\in\R\cup\{\pm\infty\}$, possibly interior to $I$. The corresponding germ of $x$ is unstable.

By Lemma~\ref{ends} we may assume, up to an inversion or a translation, that $x(t)\to0$. We have $x(t)\ne0$ eventually. Indeed, visits to the origin arbitrarily close to $\tau$ would imply constancy on a one-sided neighborhood of $\tau$ by Lemma~\ref{energy}, contradicting instability. Corollary~\ref{fixed} now gives a limiting secant. By Theorem~\ref{normalbase} we may then write $x=b+u$, where $b$ is the orthogonal projection of $x$ onto a subspace $F$ and is stable. There is a definable mapping $\gamma:F\to F^\perp$ such that, setting $v=u-\gamma(b)$, one has
\[
                   |v|=o(\dist(b,Z))
\]
for each nonempty definable $Z\subset F$ of smaller dimension. Moreover, if $v$ is eventually nonzero, its direction has no limit.

It remains to find a \emph{definable} function of $b$ by which one may divide $v$ so as to obtain a bounded curve having at least one nonzero cluster point. This is the essential difficulty of the proof. Proposition~\ref{comparison} yields a positive function $q$ such that
\[
                       0<\limsup\frac{|v|}{q(b)}<+\infty .
\]
Along a sequence realizing this upper limit we have $q(b)=o(\dist(b,Z))$. Since $b$ is stable, the latter estimate holds on the whole germ. It follows from Theorem~\ref{bend} that $v/q(b)$ converges, necessarily to a nonzero vector. Thus $v$ is eventually nonzero and $v/|v|$ converges, a contradiction.
\end{proof}

\Needspace{10\baselineskip}
\noindent\textit{Tangents and oscillation.}
The convergence of the secant, as in Thom's gradient conjecture \cite{KMP,KP}, leaves open what happens in the directions normal to it. In dimension three Cano, Moussu and Sanz \cite[Theorems~1 and~2, p.~285]{CMS} study the limit points of the lifts of a trajectory of an analytic vector field under successive point blowups. If these iterated tangents exist and the trajectory oscillates, it spirals about an invariant analytic axis. If the axis is nondegenerate, it is a twister axis in their terminology. Fortuny and Sanz \cite[Theorem~5.1, pp.~92 and~99]{FS} exclude nondegenerate twister axes for analytic gradients in dimension three, with an analytic metric. Nondegeneracy here means that the axis is not contained in the singular locus. In a different setting Grandjean and Sanz \cite{GS} prove nonoscillation for restricted analytic gradient trajectories tending to an isolated surface singularity. For a survey of the finiteness conjecture see Sanz S\'anchez \cite{Sanz}.

The graph $b+\gamma(b)$ in Theorem~\ref{normalbase} is obtained from the limiting normals to manifolds met by the curve. Its base may have dimension greater than one. Stability determines on which side of each definable boundary the base eventually lies. When the base is a line, subtracting $\gamma(b)$ and dividing by $q(b)$ amounts to looking at the displacement from an axis at a prescribed order of contact. Here the order is itself to be found. Neither invariance of the graph nor a condition on its critical points is assumed. Theorem~\ref{bend} deals with a given scale and Proposition~\ref{comparison} supplies the scale. Together they give a limiting normal direction in the situation in which Theorem~\ref{normalbase} forbids one.

\smallskip
\noindent\textit{Angular length.}
For a $C^1$ potential and the ordinary gradient equation, the fixed-center conclusion of Corollary~\ref{fixed} follows already from Do, Jentzen and Kuckuck \cite[Theorem~1.1]{DJK}. Their preprint treats arbitrary o-minimal expansions of the real field and gives finite spherical length on the whole time interval. In Section~\ref{normalangular} we adapt the change of level and truncation of its derivative from \cite[\S\S3--5]{DJK}. We give the proofs here, including the estimates for the motion of the base, the nonsmooth pieces and the visits to their boundary levels. No result of \cite{DJK} is used as a premise. The proof of Corollary~\ref{fixed} below uses polynomial boundedness even for a fixed center.

\smallskip
In the definition of stability the tail may depend on the set considered. In particular, if $b$ is stable and $H$ is a definable real-valued function defined along $b$ near the end, then $H(b)$ has a limit in $\R\cup\{\pm\infty\}$, by comparison with each real number. If moreover $b$ eventually avoids each definable set of smaller dimension, any finite definable partition has a refinement with an open cell containing a tail of $b$.

We use the usual results of o-minimal geometry, namely definable choice, curve selection, monotonicity, $C^k$ cell decomposition and uniform finiteness (see \cite{Coste}). Smooth will mean of class $C^k$ for a sufficiently large, finite $k$. For $p>0$ the notation $D\log p$ stands for $Dp/p$ and involves no assumption on the definability of the logarithm.

\Needspace{9\baselineskip}
The minimal norm and energy identities below are familiar for subgradient curves satisfying a chain rule. See Davis, Drusvyatskiy, Kakade and Lee \cite[Lemma~5.2, p.~14]{DDKL} and the minimum norm argument of Drusvyatskiy, Ioffe and Lewis in \cite[proof of Proposition~4.10, pp.~17--18 of the preprint]{DIL}. We include the argument for \eqref{D} and record the assertion about connected components.

\begin{lem}[Minimal norm selection and energy]\label{energy}
\resultbookmark{Lemma \thelem\space (Minimal norm selection and energy)}
Let $x$ be a solution of \eqref{D}. Then $\dot x(t)=V(x(t))$ for almost all $t$, where
\[
             V(q)=-\operatorname{argmin}_{v\in K(q)}|v|
\]
is a definable mapping. For any subset $S$ of $\R^n$, $x$ induces a one-to-one correspondence between the connected components of $x^{-1}(S)$ and those of $x(I)\cap S$.
\end{lem}
\begin{proof}
The mapping $K$ has compact values and relatively closed graph. This follows readily from the local boundedness of $D$ and Carath\'eodory's theorem, by passing to the limit in convex combinations of at most $n+1$ elements. Since \eqref{chain} holds for $K$ as well, setting $h=f\circ x$ we obtain, almost everywhere,
\[
           h'(t)=-|\dot x(t)|^2=\ip{w}{\dot x(t)}
                         \qquad(w\in K(x(t))).
\]
Thus $-\dot x(t)$ is orthogonal to $w+\dot x(t)$ for all such $w$, which gives the first assertion. Definability follows from the uniqueness of the element of minimum norm.

Observe next that $h(s)=h(t)$ implies that $x$ is constant between $s$ and $t$. In particular $f$ is one-to-one on $x(I)$. If $B$ is a connected component of $x(I)\cap S$, then $x^{-1}(B)=h^{-1}(f(B))$ is an interval by the monotonicity of $h$. Since the image of a connected set by $x$ is connected, the conclusion follows.
\end{proof}

We recall a useful form of the projection formula of \cite{BDLS,BP}. We give the short argument since we shall apply it repeatedly to refinements of a given partition.

\Needspace{8\baselineskip}
\begin{lem}[Projection formula]\label{pairing}
\resultbookmark{Lemma \thelem\space (Projection formula)}
Let $k\ge1$ be an integer. Any finite definable partition of $U$ admits a finite refinement into definable $C^k$ submanifolds $M$ such that $f|_M$ is of class $C^k$ and
\begin{equation}\label{pair}
             \pr_{T_qM}v=\grad_M(f|_M)(q)
                    \quad(q\in M,\ v\in K(q)).
\end{equation}
\end{lem}
\begin{proof}
Consider a $C^k$ decomposition adapted to the partition and to $f$, and let $\varphi$ be a definable chart parametrizing one of its pieces. If \eqref{pair} fails on a set of full dimension in this piece, there is a coordinate $i$ and an open box in the parameter space such that at each point $z$ of the box
\[
        \partial_i(f\circ\varphi)(z)\ne\ip{v}{\partial_i\varphi(z)}
           \quad\text{for some } v\in K(\varphi(z)).
\]
Indeed the exceptional sets corresponding to the various coordinates are definable. Applying \eqref{chain} to the image of a segment parallel to the $i$th axis gives a contradiction. Decompose separately the set where \eqref{pair} holds and its complement. The formula is preserved by restriction to a submanifold and the dimension of the complement has decreased. The result follows by induction.
\end{proof}

Combining the projection formula with Theorem~\ref{polymain} we obtain the following characterization of nonoscillation.

\Needspace{11\baselineskip}
\begin{cor}[Piecewise smoothness of subgradient curves]\label{arcs}
\resultbookmark{Corollary \thethm\space (Piecewise smoothness of subgradient curves)}
Given a finite definable partition of $U$ and $k\ge2$, take the refinement of Lemma~\ref{pairing}. For each solution $x$ of \eqref{D} one can remove finitely many points from $I$, including its endpoints if they belong to $I$, so that on each remaining open interval $x$ lies on one manifold $M$ of the refinement and satisfies everywhere
\[
                         \dot x=-\grad_M(f|_M)(x).
\]
Each of these arcs is of class $C^k$ and is either constant or has nowhere vanishing derivative.
\end{cor}
\begin{proof}
By Theorem~\ref{polymain} the relative boundaries of the sets $x^{-1}(M)$ are finite. Removing these points and the endpoints, we have on each of the resulting intervals $x(t)\in M$ and, almost everywhere, $\dot x(t)\in T_{x(t)}M$. The equation follows from \eqref{pair}, first almost everywhere and then everywhere by continuity of its right-hand side and integration. In local coordinates this vector field is of class $C^{k-1}$. The usual regularity and uniqueness results for ordinary differential equations give the last assertion.
\end{proof}

\begin{rem}
The manifolds are independent of the solution, while the subdivision of $I$ may depend on it. Conversely, taking the partition induced by $S$ and its complement in Corollary~\ref{arcs} gives Theorem~\ref{polymain}.
\end{rem}

\Needspace{12\baselineskip}
In the following length estimate all the visits to the ball are taken into account.

\begin{lem}[Length of a subgradient curve in a ball]\label{ends}
\resultbookmark{Lemma \thelem\space (Length of a subgradient curve in a ball)}
There exists $C_{\rm len}>0$ such that for every ball $B$ of radius $b>0$ and every solution $x$ of \eqref{D},
\[
                   \int_{\{t\in I:x(t)\in B\}}|\dot x(t)|\dd t\le C_{\rm len}b .
\]
At either end, $x$ has a limit in $\R^n$, possibly outside $U$, or $|x|$ tends to infinity. In the latter case, inversion and a change of time reduce the study of stability to the case of a finite limit.
\end{lem}
\begin{proof}
The set of critical values $f(\{q\in U:0\in K(q)\})$ is finite. Otherwise, by definable choice we could find a smooth curve $q(a)$ of critical points with $f(q(a))=a$ on a nondegenerate interval. Taking $v=0$ in \eqref{chain} would give $1=0$ almost everywhere.

On the inverse image of each complementary interval of the set of critical values we may use the energy $h=f\circ x$ as parameter. Indeed on every compact subinterval of such a passage $|\dot x|$ is essentially bounded and bounded away from zero, by local boundedness and closedness of the graph of $K$. In view of $h'=-|\dot x|^2$ the change of parameter is locally bi-Lipschitz. One may as well use $a=\psi(h)$ where $\psi$ is definable of class $C^2$ with nonvanishing derivative, for instance $h\mapsto h/\sqrt{1+h^2}$. Reversing time amounts to replacing $f,D$ by $-f,-D$.

Denote by $X(a)$ the reparametrized curve. Decompose the graph $a=\psi(f(q))$ into smooth definable manifolds $M$ compatible with the pieces of Lemma~\ref{pairing}. By decomposing further according to the rank and discarding finitely many values of $a$, we may assume that the projection onto $a$ is submersive. Denoting by $M_a$ the corresponding fiber in $\R^n$, we have almost everywhere
\begin{equation}\label{horizontal}
              (1,X'(a))\in T_{(a,X(a))}M,\qquad
                   X'(a)\perp T_{X(a)}M_a.
\end{equation}
Indeed, at a differentiability point which is an accumulation point of visits to $M$, tangency follows by taking difference quotients in a chart. The isolated visits form a countable set. The orthogonality follows from \eqref{pair}, since $f$ is constant on the fiber. This argument applies also to any further decomposition adapted to a prescribed definable set.

At each $(a,q)\in M$ relations \eqref{horizontal} determine a unique vector, depending definably on $(a,q)$. Its norm is majorized by the speed at $a$ of any smooth section through $(a,q)$ in $M$. Let $m(a)$ be the supremum of these norms for $q\in B$, over all pieces with nonempty fiber in $B$. Wherever $m(a)$ is finite choose definably such a point at which the norm is at least $m(a)/2$. If $m(a)=+\infty$ require instead that the norm be at least $N$, with $N>0$ arbitrary.

The sections so obtained are piecewise smooth. Their lengths, added over the intervals of smoothness, are bounded by $C_0b$ with $C_0$ independent of $B$ and $N$. Indeed each coordinate varies by at most $2b$ on every interval of monotonicity, and the number of these intervals is uniformly bounded by definability. It follows that the set where $m=+\infty$ has measure at most $C_0b/N$ for every $N$, hence is finite by definability. On the remaining levels the integral of $m$ is at most $2C_0b$, taking $m=0$ on empty fibers. Integration over the disjoint energy ranges and exhaustion give the required estimate. Each discarded level has as inverse image either a point, an interval of constancy or the empty set and so contributes no length.

If a bounded sequence of positions exists at the end in question, infinitely many exits from a larger ball would contradict the estimate. The curve therefore has finite length near this end and converges. In the other case consider $J(q)=q/|q|^2$ away from the origin. The chain rule gives the potential $f\circ J^{-1}$ and the conservative field $(DJ)^{-T}D$ evaluated at the inverse image. Since $DJ(q)DJ(q)^T=|q|^{-4}\mathrm{Id}$, $J(x)$ solves the corresponding inclusion for the new time variable given by $d\tau=|x|^{-4}dt$. Stability is preserved in both directions, by definability of the inversion and strict monotonicity of the change of time.
\end{proof}

\Needspace{7\baselineskip}
\begin{lem}[A crossing lemma]\label{crossing}
\resultbookmark{Lemma \thelem\space (A crossing lemma)}
Let $Q$ be locally absolutely continuous on an interval and assume that $\dot Q\le0$ almost everywhere on $\{|Q|<\delta\}$ for some $\delta>0$. If $Q(a)\le0$, then $Q(b)\le0$ for every $b>a$. If $\dot Q<0$ almost everywhere in the same set, $Q$ vanishes at most once.
\end{lem}
\begin{proof}
Were $Q(b)>0$, let $c$ be the last point of $[a,b]$ at which $Q\le0$. Then $Q(c)=0$ and $0<Q<\delta$ immediately to the right of $c$, which contradicts the integration of $\dot Q\le0$. In the second case $Q$ decreases strictly in a neighborhood of each zero. The existence of two zeros would thus contradict the first assertion.
\end{proof}

\section{A geometrical reduction}\label{normalspan}

Consider a continuous curve $x(t)$ tending to the origin and assume that $x(t)\ne0$ near the end under consideration. Suppose that the secants $x(t)/|x(t)|$ converge to some $e\in\Sph^{n-1}$. A hypersurface through the origin transversal to $e$ cannot be met by the curve arbitrarily close to this end. We are thus led to consider the case of tangency.

To this end, consider all definable embedded $C^1$ submanifolds $M$ which the curve meets arbitrarily close to the end. Denote by $\mathcal N(x)$ the collection of vectors $\nu$ for which there exist such a manifold $M$, a sequence $t_j$ tending to the end, and unit vectors $\nu_j$ satisfying
\[
           x(t_j)\in M,\qquad \nu_j\perp T_{x(t_j)}M,\qquad \nu_j\to\nu.
\]
The manifold $M$ is fixed along the sequence. Set
\[
     E=\operatorname{span}\mathcal N(x),\qquad F=E^\perp,\qquad
     b=\pr_F x,\qquad u=\pr_E x .
\]
Limits and asymptotic relations refer to the end under consideration. The next result applies to any continuous curve satisfying the above assumptions.

\Needspace{19\baselineskip}
\begin{thm}[A stable projection]\label{normalbase}
\resultbookmark{Theorem \thethm\space (A stable projection)}
Assume that $x$ is unstable and admits a limiting secant. With the above notation we have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0<\dim F<n$. The curve $b$ is stable and eventually avoids any given definable subset of $F$ of smaller dimension.
\item There exists a Lipschitz definable mapping $\gamma:F\to E$ with $\gamma(0)=0$ and $D\gamma(b)\to0$ such that, setting $v=u-\gamma(b)$ and $R=|v|$, one has $R>0$ cofinally and
\begin{equation}\label{normalseparation}
                   R=o(\dist(b,Z))
\end{equation}
for every nonempty definable subset $Z$ of $F$ of smaller dimension.
\item If $R>0$ eventually, then $v/R$ has no limit.
\end{enumerate}
Furthermore $R\|DP(b)\|\to0$ for every bounded definable mapping $P$ on the base with values in a Euclidean space. The preceding assertions hold in any o-minimal structure. In a polynomially bounded structure we also have $R\|Dp(b)\|/p(b)\to0$ for every positive definable function $p$. Here and in the sequel mappings on the base need only be defined on a definable set containing $b$ eventually.
\end{thm}
\begin{proof}
\textup{(i)} Suppose that $b$ meets a definable subset of $F$ of smaller dimension cofinally. By taking a finite decomposition into manifolds, we find one such manifold $M$ visited cofinally. A sequence of unit normals to $M$ in $F$ has a convergent subsequence. Since these vectors are also normal to $M+E$ at the corresponding points $x(t_j)$, their limit belongs to $E\cap F$, a contradiction. Applying this observation to the boundary of each definable subset of $F$ proves the stability of $b$. In particular $E\ne\{0\}$, since otherwise $x=b$.

Let $\nu\in\mathcal N(x)$. By curve selection there is a definable arc on the corresponding manifold tending to the origin with secant tending to $e$, together with unit normals tending to $\nu$. Parametrize the arc by its distance to the origin. By monotonicity and the mean value theorem applied to its coordinates, the derivative of the arc tends to $e$. Taking limits in the orthogonality relation gives $\ip{\nu}e=0$. Hence $e\in F$.

\textup{(ii)} Choose in $\mathcal N(x)$ a basis $n_1,\ldots,n_j$ of $E$, and let $\kappa>0$ satisfy
\[
                 |w|\le \kappa\max_i|\ip{n_i}w|\qquad(w\in E).
\]
We first show that for each $\eta>0$ one may find definable functions $g_i^\eta:n_i^\perp\to\R$ of Lipschitz constant at most $\eta$ such that each of the functions
\[
        Y_i^\eta(x)=\ip{n_i}x-g_i^\eta(\pr_{n_i^\perp}x)
\]
vanishes cofinally along $x$. Of course the corresponding times need not be the same for two distinct indices.

Indeed, fix $i$ and consider on the manifold giving rise to $n_i$ the set of points where the projection of $n_i$ onto the tangent space has norm less than $\epsilon$, with $0<\epsilon<1$. Projection along $n_i$ is immersive on this set. The fibers are discrete, hence finite. By cell decomposition we thus obtain finitely many smooth graphs over submanifolds of $n_i^\perp$. The norms of the differentials of their height functions are bounded by $\epsilon/\sqrt{1-\epsilon^2}$, as is seen by applying the tangent space estimate to a unit tangent vector of the graph.

By the quasi-convex decomposition theorem of Kurdyka and Parusi\'nski \cite[Theorem~1.2]{KP}, one may cover each base by finitely many definable pieces so that two points of a piece can be joined in it by a path of length at most $M_n$ times their distance, where $M_n$ depends only on the dimension. Integrating along such paths, we obtain the Lipschitz constant $M_n\epsilon/\sqrt{1-\epsilon^2}$ for the height functions. Choose $\epsilon$ so that this quantity is at most $\eta$, retain a graph visited cofinally, and extend its height $g$ from its domain $H$ to $n_i^\perp$ by the formula
\[
             g_i^\eta(s)=\inf_{z\in H}\{g(z)+\eta|s-z|\}.
\]
Clearly $g_i^\eta(0)=0$, since the graph accumulates at the origin.

For fixed $b\in F$ consider now the system $Y_i^\eta(b+w)=0$, $i=1,\ldots,j$, with unknown $w\in E$. Inverting the mapping $w\mapsto(\ip{n_i}w)_i$ gives a fixed point problem with Lipschitz constant at most $\kappa\eta$. For $\kappa\eta<1/2$ denote its unique solution by $\gamma_\eta(b)$. The mapping $\gamma_\eta$ is definable, vanishes at zero and satisfies
\[
 \operatorname{Lip}(\gamma_\eta)\le2\kappa\eta,\qquad
 |w-\gamma_\eta(b)|\le2\kappa\max_i|Y_i^\eta(b+w)|\quad(w\in E).
\]

Let $Z$ be as in \textup{(ii)} and put $d=\dist(\cdot,\overline Z)$. By \textup{(i)}, $d$ is positive and smooth in a neighborhood of each $b$ sufficiently near the end, and $|\nabla d(b)|=1$. Indeed $d$ is $1$-Lipschitz and its derivative towards a nearest point is $-1$. We claim that neither one of the equalities
\[
                         Y_i^\eta(x)=\pm2\eta\,d(b)
\]
can hold cofinally. Indeed, writing $s=\pr_{n_i^\perp}x$, the corresponding sets are the graphs, in the direction $n_i$, of
\[
                   s\longmapsto g_i^\eta(s)\pm2\eta\,d(\pr_F s).
\]
Restrict $s$ to the inverse image by $\pr_F$ of the open definable set where $d$ is positive and smooth. This is legitimate since $\pr_F s=b$ along the curve. Decompose this domain into smooth pieces adapted to $g_i^\eta$ and let $\xi$ be the gradient of the restriction of $g_i^\eta$ to one such piece. Then $\xi\in n_i^\perp$, $|\xi|\le\eta$, and
$n_i-\xi\mp2\eta\nabla d(\pr_F s)$ is normal to the corresponding graph, as is seen by pairing with a tangent vector. Its projection onto $F$ has norm at least $\eta$, while its norm is at most $1+3\eta$. Cofinal visits to one such piece would therefore yield, after normalization, a limiting normal outside $E$. The claim follows. Since $Y_i^\eta(x)$ vanishes cofinally, continuity and the fixed point estimate give eventually
\[
                   |u-\gamma_\eta(b)|\le4\kappa\eta\,d(b).
\]

There is a slight difficulty here, inasmuch as the graph itself depends on $\eta$. Fix once and for all $\eta_0>0$ with $\kappa\eta_0<1/2$, and set $\gamma=\gamma_{\eta_0}$. At the cofinal zeros of $Y_i^{\eta_0}(x)$ we obtain, sufficiently near the end,
\[
       |Y_i^{\eta_0}(b+\gamma_\eta(b))|
                    \le4\kappa(1+\eta_0)\eta\,d(b).
\]
Observe that this inequality involves $b$ alone. By stability it holds eventually, and this for each $i$. Applying the fixed point estimate for $\eta_0$ to $\gamma_\eta(b)$, we deduce that
\[
       R\le |u-\gamma_\eta(b)|+|\gamma_\eta(b)-\gamma(b)|
            \le [4\kappa+8\kappa^2(1+\eta_0)]\eta\,d(b).
\]
Since $\eta\in(0,1/(2\kappa))$ is arbitrary we obtain \eqref{normalseparation}. The same reasoning applies to any fixed $\eta$ in place of $\eta_0$. Consequently $|\gamma(b)-\gamma_\eta(b)|=o(d(b))$ for each such $\eta$ and every $Z$ as above. Finally, $R$ cannot vanish identically near the end since $x=b+\gamma(b)$ would then be stable.

To see that $D\gamma(b)\to0$, let us first note that if a definable scalar function $H$ satisfies $|H(b)|=o(d(b))$ for all the distances considered above, then $DH(b)\to0$. Otherwise $|\partial_i H(b)|\ge c>0$ cofinally for some $i$. In a fixed box about zero, decompose the lines parallel to the $i$th axis into intervals according to the signs of $H$, $\partial_iH$ and $|\partial_iH|-c$, ensuring smoothness on the open pieces. Integrating towards the endpoint in the direction in which $|H|$ decreases gives $|H(b)|\ge c\,\dist(b,Z)$ along this sequence, where $Z$ is the set of endpoints. This set is definable of smaller dimension, as are the exceptional sets of the decomposition, which $b$ eventually avoids. This proves the assertion. Apply it componentwise to $\gamma-\gamma_\eta$ and use $\operatorname{Lip}(\gamma_\eta)\le2\kappa\eta$, letting $\eta\downarrow0$.

\textup{(iii)} Suppose $v/R\to e'$ with $R$ eventually positive. At the zeros of $Y_i^{\eta_0}(x)$ we have $|\ip{n_i}v|\le\eta_0|v|$, since $Y_i^{\eta_0}(b+\gamma(b))=0$. Thus $|\ip{n_i}{e'}|\le\eta_0$ for all $i$, whence $1\le \kappa\eta_0<1/2$, a contradiction.

For each $i$, decompose the lines parallel to the $i$th axis in a fixed box as above, respecting the domain of $P$. We may assume that the $i$th partial derivative of each component has constant sign and monotone modulus. Integrating towards the endpoint in the direction of nondecreasing modulus bounds the absolute value of this derivative by $2\sup|P|/\dist(b,Z)$ for the corresponding endpoint set $Z$. The assertion follows from \eqref{normalseparation}.

For $p>0$ proceed similarly on its domain with the definable function $\partial_i p/p$. Denote by $l$ the distance along the line to the indicated endpoint. We claim that $l|\partial_i p|/p$ is bounded. Otherwise we could choose definably, for all large $t$, a point where this product exceeds $t$. Integration of the logarithmic derivative from this point to the midpoint of the segment joining it to the endpoint shows that the larger of the two values of $p$ divided by the smaller is at least $\exp(t/2)$. This contradicts polynomial boundedness since the quotient is definable in $t$. Now $l\ge\dist(b,Z)$, and \eqref{normalseparation} gives the desired estimate.
\end{proof}

\Needspace{12\baselineskip}
\section{Angular length over a stable base}\label{normalangular}

For $x=zy$, $z=|x|>0$ and $|y|=1$, the length of $y$ may be infinite even if $x$ has finite length and tends to zero. We shall estimate the length of $y$ for a subgradient trajectory, allowing the center to move along a graph. The estimate will also apply on an interval where the angular coordinate is defined only between two contacts with the graph.

\medskip
\noindent\textit{Base sets and uniformity.}
Let $O$ be a definable open subset of $\R^k$, $k\ge1$. Fix a family $\mathcal F$ of definable subsets of $O$, called \emph{large sets}, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The family is closed under finite intersections and passage to larger definable sets in $O$. It contains a bounded set and no set of dimension less than $k$.
\item For every definable subset of $O$, either it or its complement is large.
\end{enumerate}
For example, take all the definable sets containing a tail of a bounded stable curve which eventually avoids each lower-dimensional definable set. The same definition works on a set of times accumulating at the end if these properties hold relative to that set. A third example, involving a free radius, will be given in Lemma~\ref{freeradius}.

In any finite definable partition of $O$ exactly one member is large. Thus we can always restrict a large set to a large open cell and require any prescribed finite list of definable base functions to be smooth there. An assertion \emph{at $\mathcal F$} holds on a large set. The notation $u=o(1)$ means that for each $\varepsilon>0$ the inequality $|u|<\varepsilon$ holds on a large set which may depend on $\varepsilon$. For $u=O(1)$ a single bound holds on a large set. Uniformity on the fibers means that on this same set the estimate holds at \emph{every} admissible point of each fiber.

Given a definable field $V$ of the base, we say that a nonnegative definable function $\mathcal{A}$ is \emph{controlled by $V$} if on a large open cell
\[
          \mathcal{A}(z)\le \sum_{\nu=1}^l a_\nu|DP_\nu(z)V(z)|
\]
for fixed $a_\nu\ge0$ and bounded smooth definable scalar functions $P_\nu$ on that cell. The list is finite and may depend on $V$. Vector-valued functions in a control stand for the list of their components.

\medskip
\noindent\textit{The metric.}
Let $Y$ be the unit sphere in $\R^m$ or a bounded open ball in $\R^m$, $m\ge1$. Let $\Theta$ be a smooth definable immersion on a relatively open definable part of $O\times Y$. Restrict it to $\Theta^{-1}(U)$, and denote the resulting fiber by $Y_z$. Assume $Y_z\ne\varnothing$ at $\mathcal F$. Write $|v|_1^2=\ip{v}{v}_1=v^TT_1(z,y)v$, where $T_1$ is a definable symmetric positive definite matrix. Fix $\kappa_1\ge1$ such that
\[
                  \kappa_1^{-1}|v|\le |v|_1\le\kappa_1|v|
\]
uniformly on the fibers at $\mathcal F$. We use this norm for vertical vectors, also in operator norms $\|\cdot\|_1$ from the Euclidean base. Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a positive definable scale $d(z)$ such that at $\mathcal F$
\begin{equation}\label{angslow}
 d\|DP\|=o(1)\quad(P\text{ bounded}),\qquad
 d\|Dp\|/p=O(1)\quad(p>0)
\end{equation}
for any definable $P,p$ on a large base set.
\item For $\xi\in T_yY$ the Euclidean metric reads
\[
 |D\Theta(w,\xi)|^2=w^T M(z,y)w +d^2|\xi+\mathsf{B}(z,y)w|_1^2,
                    \qquad \mathsf{B}w\in T_yY .
\]
There is a reference matrix $M_0(z)$ such that $M$ and $M_0$ are symmetric positive definite, bounded together with their inverses uniformly on the fibers at $\mathcal F$. The coefficients are definable and, for a bounded definable map $H$ of the base, uniformly in $y,w$ at $\mathcal F$,
\begin{equation}\label{angmetric}
      |\mathsf{B} w|_1+d^{-1}|(M-M_0)w|\le C|DH(z)w|.
\end{equation}
\end{enumerate}
In particular $d\to0$, by applying \eqref{angslow} to the identity on a bounded large set. In ordinary polar coordinates $d=z$, $M=M_0=1$, $T_1=\mathrm{Id}$ and $\mathsf{B}=0$.

\Needspace{11\baselineskip}
\begin{thm}[Angular convergence in a tube]\label{angletube}
\resultbookmark{Theorem \thethm\space (Angular convergence in a tube)}
Let $x(t)=\Theta(z(t),y(t))$ be a solution germ with a given locally absolutely continuous lifting. Suppose $z$ is bounded, stable and eventually avoids every lower-dimensional definable subset of $O$. Under the preceding assumptions with $\mathcal F$ the family of definable sets eventually containing $z$, the curve $y$ has finite length on a tail and therefore converges.
\end{thm}

We shall first work with an arbitrary family $\mathcal F$ as above. The proof for a single germ is given on page~\pageref{proofangletube}. A \emph{lifted interval} is any interval on which a solution of \eqref{D} has a specified locally absolutely continuous lifting $(z,y)$ in the chart. We allow different solutions on different intervals. We use $f(z,y)$ for the expression $f(\Theta(z,y))$ in these coordinates. On the smooth pieces below, $(w,\xi)$ denotes a candidate for the lifted velocity and $g$ the norm of the vertical gradient divided by $d^2$.

Our aim is to find a single field $V$ of the base such that, with $K_0\ge1$ and $\mathcal{A}_0$ controlled by $V$,
\begin{equation}\label{angglobal}
              |w-V|/d\le K_0(g+\mathcal{A}_0).
\end{equation}
Lemmas~\ref{velocities}--\ref{midpoint} provide pointwise estimates for this purpose. Lemmas~\ref{primitive} and~\ref{intervalestimate} give a large open set and one bound for all compact lifted intervals in it satisfying \eqref{angglobal} almost everywhere. Only then shall we choose $V$ for the particular germ of Theorem~\ref{angletube}.

\medskip
\noindent\textit{Velocities on the fibers.}
We take all vertical orthogonal projections and orthogonal complements with respect to $\ip{\cdot}{\cdot}_1$. A dot denotes the differential on the given piece evaluated at the candidate. At almost every visit to the piece this is time differentiation along the lift.

\Needspace{14\baselineskip}
\begin{lem}[Velocity on a smooth piece]\label{velocities}
\resultbookmark{Lemma \thelem\space (Velocity on a smooth piece)}
After a finite definable decomposition of the chart domain and deletion of lower-dimensional base images the projection onto $z$ is submersive on each piece. Denote by $T$ its vertical tangent space, by $\pi$ the projection onto $T$, and by $(w,Nw)$ the unique tangent lift with $Nw\perp_1 T$. Define
\[
  P\in T,\quad d^2\ip{P}{\tau}_1=df(0,\tau)\quad(\tau\in T),\qquad
  g=|P|_1,\qquad \mathcal B=N+(\mathrm{Id}-\pi) \mathsf{B} .
\]
On a piece $S$ write $D_N L[h]=\mathrm d(L|_S)(h,Nh)$, identifying base covectors with columns. Then the system
\begin{equation}\label{anghorizontal}
 \xi=Nw-P-\pi \mathsf{B}w,\qquad
 D_N f=-(M+d^2 \mathcal B^T T_1\mathcal B)w+d^2 \mathsf{B}^TT_1 P
\end{equation}
defines a unique tangent candidate $(w,\xi)$ at every point. It is definable and agrees with $(\dot z,\dot y)$ almost everywhere on any lifted interval avoiding the deleted images.
\end{lem}
\begin{proof}
Partition the inverse images of the manifolds of Lemma~\ref{pairing} into smooth definable pieces on which the projection has constant rank. The images of rank less than $k$ have smaller dimension by the constant rank theorem and definability. On each remaining piece, the possible vertical components of a lift of $w$ form a translate of $T$, which gives $N$. The lifts, projections and gradients are definable by their characterizing linear equations.

At almost every visit to a piece $S$ the derivative of the lift is tangent to it. Indeed the isolated visits are countable, and elsewhere we take difference quotients along returns in a chart of $S$. At such times \eqref{pair} gives, for every $(h,\tau)\in T_{(z,y)}S$,
\[
       df(h,\tau)=-\ip{D\Theta(w,\xi)}{D\Theta(h,\tau)} .
\]
This follows because $D\Theta(h,\tau)$ is tangent to the corresponding manifold in $U$ and $-\dot x\in K(x)$. It is immaterial whether the immersion has other sheets at $x$.

Test first against $(0,\tau)$, $\tau\in T$. We obtain $\pi(\xi+\mathsf{B}w)=-P$. Since $\xi-Nw\in T$, this gives the first equation and $\xi+\mathsf{B}w=\mathcal B w-P$. Testing against $(h,Nh)$ now gives
\[
 D_N f[h]=-h^TMw-d^2\ip{\mathcal B w-P}{\mathcal B h+\pi \mathsf{B}h}_1 .
\]
Orthogonality gives the second equation of \eqref{anghorizontal}. Conversely these tests span the tangent space. The base matrix $M+d^2\mathcal B^TT_1\mathcal B$ is positive definite, so the system is solvable uniquely even at points not visited by a solution.
\end{proof}

Given a smooth definable function $c$ of the base, we set $V_c=-M_0^{-1}\nabla c$ and $h_c=|f-c|/d^2$. The following estimate compares the projected velocity to the gradient field associated with $c$.

\Needspace{11\baselineskip}
\begin{lem}[Comparison with a base field]\label{baseestimate}
\resultbookmark{Lemma \thelem\space (Comparison with a base field)}
For any definable vector field $V$ on a large base set one has at $\mathcal F$
\begin{equation}\label{angsel}
       \sup_y d\|N\|_1=o(1),\qquad
       \sup_y |NV|_1\ \text{is controlled by }V.
\end{equation}
Moreover, for each such $c$ on a large open cell there exists a function $\mathcal{A}_c$ controlled by $V_c$ such that, uniformly on the fibers,
\begin{equation}\label{angbase}
             |w-V_c|/d \le C(g+h_c+\mathcal{A}_c).
\end{equation}
\end{lem}
\begin{proof}
\emph{Selection on an open cell.}
Here and below the supremum of a nonnegative quantity on an empty fiber is zero. For clarity, let $R(z,y)$ be such a definable quantity, possibly restricted to a definable part of the fiber. Its supremum is definable with the value $+\infty$ allowed. If on every smooth definable section over a large open cell $R$ tends to zero at $\mathcal F$, so does the supremum. Otherwise for some $\varepsilon>0$ the set of $z$ with a witness $R>\varepsilon$ is large. Definable choice and decomposition give a smooth witness on a large open cell, lying in one fixed piece, a contradiction.

If on each such section $R=O(1)$, the supremum is $O(1)$ as well. On a large set of infinite suprema we could prescribe $R\ge1/d$, whereas on a large set of finite positive suprema we may select $R$ at least half the supremum. In particular, once finiteness is known, to bound a supremum by a control we need only the functions attached to one section attaining at least half the supremum. In each application we restrict to the large open cell of the selection, refining it for all compositions to be differentiated. Different selections can require different cells. We intersect only finitely many of them.

\emph{The normal lifts.}
On any such section $y=\iota(z)$ of one piece, the vector $(h,D\iota[h])$ is tangent. Therefore
\[
           N=(\mathrm{Id}-\pi)D\iota,\qquad
           d\|N\|_1\le\kappa_1d\|D\iota\|=o(1)
\]
by \eqref{angslow} applied to the bounded coordinates of $\iota$ on this cell. The first selection argument gives the uniform bound. In particular $\sup_y|NV|_1$ is finite on a large set, as $V(z)$ is fixed on each fiber. A section $\iota_V$ attaining at least half this supremum gives $\sup_y|NV|_1\le2\kappa_1|D\iota_V V|$. This proves \eqref{angsel}. For $\mathsf{B}$ the two estimates follow directly from the bounded components of $H$ in \eqref{angmetric} and \eqref{angslow}. Hence both estimates hold also for $\mathcal B$.

\emph{The relative derivative.}
We claim that $\|D_N(f-c)\|\le Cd(g+h_c)$. For a section $\iota$ in one piece put $u(z)=f(z,\iota(z))-c(z)$. On a further large open cell either $u=0$ identically or $|u|>0$ with fixed sign of $u$. In the second case the positive-function estimate in \eqref{angslow} applied to $|u|$ gives $\|Du\|\le C|u|/d$ and the same inequality holds in the first case. As $D\iota-N=\pi D\iota$ there,
\[
    D_N(f-c)[h]=Du[h]-d^2\ip{P}{D\iota[h]}_1 .
\]
Thus $\|D_N(f-c)\|\le Cdh_c+o(1)dg$ on the section. A nonzero numerator with $g+h_c=0$ on a large projection would give a section contradicting this estimate. On the part where $g+h_c>0$, apply the boundedness argument to $R=\|D_N(f-c)\|/(d(g+h_c))$. This proves the claim uniformly.

Writing $M_{\rm eff}=M+d^2 \mathcal B^T T_1\mathcal B$, we have
\[
 M_{\rm eff}(w-V_c)=-D_N(f-c)+d^2 \mathsf{B}^TT_1 P-(M_{\rm eff}-M_0)V_c .
\]
The inverse is uniformly bounded since $M_{\rm eff}\ge M$. After division by $d$, the second term on the right has norm at most $d\|\mathsf{B}\|_1g=o(1)g$, and the last one is bounded by
\[
             C|DH\,V_c|+d\|\mathcal B\|_1\,|\mathcal B V_c|_1 .
\]
These estimates give \eqref{angbase} with a control furnished by the entries of $H$ and of the section for $|NV_c|_1$.
\end{proof}

In view of \eqref{angbase} it is natural to look for levels for which $h_c$ is majorized by a multiple of $g$. A finite list suffices if the choice may depend on $y$.

\Needspace{10\baselineskip}
\begin{lem}[Ordered levels]\label{levels}
\resultbookmark{Lemma \thelem\space (Ordered levels)}
On a large open base cell there exist smooth definable functions $c_1<\cdots<c_{N_0}$ taking values in the closure of the range of $f$ on the corresponding fiber and satisfying
\begin{equation}\label{angcent}
                         \min_j |f-c_j|\le C d^2g
\end{equation}
at every point of the fiber. More generally one may start with a definable family of subsets of a fixed bounded $Y$, decomposed into finitely many smooth pieces submersive over the base, and a definable function smooth on each piece. Only the vertical differential defining $P$, the positive base scale and the uniform norm comparison are needed. The conclusion then holds on each open cell of a suitable finite base decomposition with nonempty fibers, independently of $\mathcal F$.
\end{lem}
\begin{proof}
For fixed $z$ denote by $m(z,s)$ the infimum of $g$ on the level $f(z,\cdot)=s$, whenever this level is nonempty. Observe that any definable family of sections $s\mapsto\iota(z,s)$ of these levels has uniformly bounded lengths, summed over its smooth arcs. Indeed the coordinates are uniformly bounded, as is the number of their intervals of monotonicity. This holds also in the presence of additional parameters. We may always subdivide the arcs so that each lies in a single piece, in which case
\[
                        1=d^2\ip{P}{\partial_s\iota}_1.
\]
It follows that there are only finitely many values of $s$ for which $m(z,s)=0$. Otherwise, by definability, they would contain an interval of positive length. Selecting $g<\epsilon$ there, with $\epsilon>0$ as an additional parameter, would give a section of Euclidean length at least that of the interval divided by $\kappa_1 d^2\epsilon$, a contradiction.

On the remaining levels select $g\le2m(z,s)$ definably. Use a cylindrical decomposition in $(z,s)$, with $s$ last, compatible with the realized set, its zero-infimum levels and the pieces of the selected points. Refine it so that each selected section is smooth on its band, stays in one piece and $m(z,\cdot)$ is monotone there. All numbers of intervals and isolated points are uniformly bounded. We take as levels $c_j$ all realized point cells (in particular the values with $m=0$) and all finite endpoints of realized intervals. They can be ordered smoothly after refinement of the base.

Let $s$ belong to such an interval. By monotonicity, towards one of its endpoints we have $m(z,\cdot)\le m(z,s)$, and either endpoint will do if $m$ is constant. For any $s'$ between $s$ and that endpoint, integration of the preceding identity gives
\[
 |s-s'|\le 2\kappa_1 d^2m(z,s)\left|\int_{s'}^s |\partial_u\iota(z,u)|\dd u\right|
 \le C d^2m(z,s).
\]
In particular the endpoint is finite, even if the interval is unbounded. Letting $s'$ tend to it and using $m(z,s)\le g$ gives the desired inequality.
\end{proof}

The next lemma will allow us to replace two consecutive levels by a single one when their midpoint is attained cofinally.

\Needspace{9\baselineskip}
\begin{lem}[A midpoint crossing controls its gap]\label{midpoint}
\resultbookmark{Lemma \thelem\space (A midpoint crossing controls its gap)}
For two consecutive levels $c_j<c_{j+1}$ of Lemma~\ref{levels}, set $\Delta=c_{j+1}-c_j>0$, $c=(c_{j+1}+c_j)/2$ and $q=(f-c)/\Delta$. Assume that on every fiber of a large base set there exists a candidate velocity with $|q|\le1/4$ and $\dot q\ge0$. Then
\begin{equation}\label{angmerge}
                \Delta/d^2\ \text{is controlled by }V_c.
\end{equation}
In the setting of Theorem~\ref{angletube}, with time directed towards the end, cofinal zeros of $q$ imply the candidate condition.
\end{lem}
\begin{proof}
The existence of such a candidate is a definable condition on $z$. For the family of a single germ, if its negation held on a large set, we would have $\dot q<0$ for every candidate throughout the band on a tail. The locally absolutely continuous function $q$ evaluated along the trajectory would then have at most one zero there by Lemma~\ref{crossing}. This proves the assertion concerning cofinal visits.

For a general $\mathcal F$ select a witness $y=\iota(z)$ on a large open cell, with $\iota$ smooth in a single piece and $\bar q(z)=q(z,\iota(z))$ smooth. Since the distance of $f$ to every level $c_i$ is at least $\Delta/4$, including at either edge of the band, \eqref{angcent} yields $\Delta/d^2\le Cg$ and $h_c\le Cg$. By \eqref{anghorizontal},
\[
  \dot q=D_N q[w]-\frac{d^2}{\Delta}(g^2+\ip{P}{\mathsf{B}w}_1).
\]
Indeed the vertical part left after subtracting the normal lift is $-P-\pi \mathsf{B}w$. On the selected cell we also have
\[
       D\bar q[w]-D_Nq[w]=(d^2/\Delta)\ip{P}{D\iota[w]}_1 .
\]
Since $\dot q\ge0$ and $0<\Delta/d^2\le Cg$, division by $d^2g/\Delta$ gives, using \eqref{angmetric},
\[
             g\le C\big(|D\bar q\,w|+|D\iota\,w|+|DH\,w|\big).
\]
The three mappings $\bar q,\iota,H$ are bounded. Hence, by \eqref{angslow} and \eqref{angbase}, replacing $w$ by $V_c$ in the right-hand side costs at most $o(1)(g+\mathcal{A}_c)$. Absorbing the term in $g$ gives \eqref{angmerge}.
\end{proof}

\medskip
\noindent\textit{One estimate for all passages.}
For the next two lemmas fix a definable field $V$, a constant $K_0\ge1$ and a function $\mathcal{A}_0$ controlled by $V$. Put $E_0=|w-V|/d$. All three data are fixed before the choice of a compact lifted interval $I$. We shall require \eqref{angglobal} almost everywhere on $I$ and $z(I)$ contained in the specified large open set. The estimate makes no assumption on stability of the individual passage or existence of a lift beyond its endpoints.

In the proof of the finite length property by means of the Kurdyka--{\L}ojasiewicz inequality, one desingularizes the potential by composing it with an increasing function (see \cite{K,BDL}). Here this function depends on $z$. We shall therefore have to estimate its variation with respect to $z$ as well.

\Needspace{9\baselineskip}
\begin{lem}[A bounded primitive on the open bands]\label{primitive}
\resultbookmark{Lemma \thelem\space (A bounded primitive on the open bands)}
On a large open base cell $W_0$ there exist a bounded continuous definable function $Z:W_0\times\R\to\R$, finitely many strictly ordered smooth definable levels $s_i(z)$ and a function $\mathcal{A}\ge \mathcal{A}_0$ controlled by $V$ with the following property. On any compact lifted interval $I$ with $z(I)\subset W_0$ satisfying \eqref{angglobal} almost everywhere, the trace of $Z$ is locally absolutely continuous whenever $f$ lies in an intervening open band and there satisfies
\[
                        \dot Z\le -g/8+C \mathcal{A}\qquad\text{a.e.}
\]
\end{lem}
\begin{proof}
In this proof $s$ denotes the potential value, and $q$ will denote a new coordinate on the line of levels. We first construct a bounded increasing change of variable $s\mapsto q(z,s)$. Refine the partition of Lemma~\ref{levels} so that on each realized band $\alpha(z)<s<\beta(z)$ the smooth section $\iota$ satisfies $g_{\rm sel}\le2m(z,s)$ and each of its coordinates is either constant, strictly increasing or strictly decreasing in $s$, with the choice fixed on the band. Here $g_{\rm sel}=g(z,\iota(z,s))$. Set
\[
 q(z,s)-q(z,\alpha^+)=
           2\kappa_1\sum_\nu|\iota_\nu(z,s)-\iota_\nu(z,\alpha^+)|.
\]
Starting from zero at $-\infty$, add the successive increments, using those of $s/\sqrt{1+s^2}$ on intervals of unrealized values. All endpoint values are taken by one-sided limits, including at infinity. We include the finite cuts in the list of boundary levels. The number of bands is uniformly bounded, hence so is $q$. On the realized open bands, the identity used in the proof of Lemma~\ref{levels} yields
\[
 q_s=2\kappa_1\sum_\nu|\partial_s\iota_\nu|\ \ge\ 2/(d^2 g_{\rm sel})\ \ge\ 1/(d^2g).
\]
Thus $q(z,\cdot)$ is strictly increasing on every open band. At each finite cut we assign the accumulated value of the preceding increments. The new increment starts at zero even if the two one-sided sections have different limits. Hence $q(z,\cdot)$ is continuous and strictly increasing on $\R$.

Here is the joint continuity argument. The one-sided limits of the coordinates of the sections, the finite cuts and the accumulated increments are definable functions of $z$. Restrict to a large open cell where these functions are smooth and the order and types of the bands are fixed. Within each open band the formula for $q$ is jointly continuous and smooth, since the sign of each coordinate increment is fixed by monotonicity. At $(z_0,s_0)$ on a cut, choose $s_-<s_0<s_+$ in the two neighboring open bands so that the values of $q(z_0,s_\pm)$ differ from $q(z_0,s_0)$ by less than $\varepsilon$. The strict inequalities placing $s_\pm$ in their bands persist near $z_0$. There the two values $q(z,s_\pm)$ vary continuously and bound $q(z,s)$ for every $s\in[s_-,s_+]$. This proves continuity also at the cut.

Let $Q=q(z,f)$ and $L=q_s d^2$. On the open realized bands $Lg\ge1$, and \eqref{anghorizontal} gives
\[
                  \dot Q=D_N Q[w]-L(g^2+\ip{P}{\mathsf{B}w}_1).
\]
We restrict the suprema involving $Q$ to points whose potential is in these open bands. Choose any smooth section $y=\zeta(z)$ on a large open cell in this set, refining the cell so that the graph stays in one piece and one band. The two bounded base maps to use in \eqref{angslow} are
\[
          \zeta(z),\qquad \widehat Q(z)=q(z,f(z,\zeta(z))).
\]
Since $D\zeta-N=\pi D\zeta$ and the vertical gradient of $Q$ is $LP$,
\[
 D\widehat Q[h]=D_N Q[h]+L\ip{P}{D\zeta[h]}_1,\qquad
 \frac{|D_N Q[h]|}{Lg}
 \le |D\widehat Q[h]|+\kappa_1|D\zeta[h]|.
\]
First apply the selection argument of Lemma~\ref{baseestimate} to $d\|D_N Q\|/(Lg)$. The right side for unit $h$, multiplied by $d$, tends uniformly to zero along any selected section. Hence the supremum is $o(1)$. Now $\sup_y |D_N Q[V]|/(Lg)$ is finite on a large set. Selecting within a factor two for this second quantity gives a control by the derivatives along $V$ of its own $\widehat Q,\zeta$. If there are no open realized bands the suprema are zero. Put
\[
 S_0=\sup_y\frac{|D_NQ[V]|}{Lg}+\sup_y |\mathsf{B}V|_1,\qquad
 \eta=S_0+\mathcal{A}_0/4 .
\]
Both functions are definable and controlled by $V$. Take a large open cell where $\eta$ is smooth and
$d\sup_y(\|D_N Q\|/(Lg))+d\sup_y\|\mathsf{B}\|_1\le1/(4K_0)$. Dividing the expression of $\dot Q$ by $Lg$, we thus obtain an upper bound of $-g+S_0+E_0/(4K_0)$. In view of \eqref{angglobal} this gives
\[
                   \dot Q\le Lg(-3g/4+\eta).
\]

The factor $Lg\ge1$ may be arbitrarily large when the expression in parentheses is positive. This leads us to truncate the derivative of the change of variable.

Fix a bounded interval $[0,M_*]$ containing the range of $q$ and denote by $s=\sigma(z,q)$ the inverse change of variable on its image. On each realized open band, evaluating $L$ at $(z,\sigma(z,q))$, put $\mu=\min(1,1/(\eta L))$, with $\mu=1$ if $\eta=0$, and put $\mu=0$ elsewhere.

Let us give an explicit definable primitive $\Psi$ of $\mu$ with respect to $q$. Subdivide $[0,M_*]$ at the images of the band endpoints, including the limits at infinity, and refine according to the three possible expressions for $\mu$. Work on a large open cell with a fixed ordered subdivision, so that each moving interval belongs to one of these cases throughout the cell. For each resulting interval $(\alpha,\beta)$ set $v=\max(\alpha,\min(q,\beta))$ and add, according as $\mu$ equals $0$, $1$ or $1/(\eta L)$, the quantity
\[
          0,\qquad v-\alpha,\qquad
          \frac{\sigma(z,v)-\sigma(z,\alpha^+)}{\eta d^2}.
\]
In the last case $\eta>0$ and $0<\partial_q\sigma=d^2/L\le\eta d^2$, so both one-sided limits of $\sigma$ are finite and are used at the endpoints. Each summand lies between zero and $\beta-\alpha$ and varies only on its own interval, with derivative at most one. The sum $\Psi$ is thus definable, bounded and $1$-Lipschitz in $q$, with $\partial_q\Psi=\mu$ on the smooth strips. For joint continuity, refine the base so that the ordered cuts of this subdivision and the values of $\Psi$ on their graphs are continuous. These are functions of $z$ alone, including the values at $0,M_*$. At a moving cut $u=\alpha(z)$ use
\[
  |\Psi(z,u)-\Psi(z_0,\alpha(z_0))|
   \le |u-\alpha(z)|+
          |\Psi(z,\alpha(z))-\Psi(z_0,\alpha(z_0))| .
\]
Both terms tend to zero as $(z,u)\to(z_0,\alpha(z_0))$. In the interior of a strip the displayed summands are continuous after refining for their endpoint data, since the inverse $\sigma$ is smooth there wherever used, by $q_s>0$. Thus $Z(z,s)=\Psi(z,q(z,s))$ is jointly continuous by composition.

We refine the subdivision so that $\Psi$ is jointly smooth between consecutive cuts. To each cut $q=\alpha(z)$ of this subdivision, including the truncation cuts, we associate the level $\sigma(z,\alpha(z))$ whenever $\alpha(z)$ belongs to the image of $q(z,\cdot)$. Adjoin these finite levels to the previous boundary levels. After refining the base and identifying coincident levels we obtain the strictly ordered list $s_i(z)$. Thus on each remaining open band both changes of variable are smooth.

On the open realized strips, at any candidate satisfying \eqref{angglobal}, we claim that
\[
              \mu\dot Q\le -g/4+ 25\eta/48 .
\]
Indeed, if $g\ge2\eta$ then $\mu Lg\ge1$, including when $\eta=0$, and the result follows from the estimate on $\dot Q$. If $g<2\eta$ and $\dot Q\le0$, then $\mu\dot Q+g/4\le\eta/2$. Otherwise $\dot Q>0$ and $\mu L\le1/\eta$, whence
\[
 \mu\dot Q+g/4\le 5g/4-3g^2/(4\eta)\le25\eta/48 .
\]

It remains to estimate the variation of $\Psi$ with respect to $z$. For a definable selection $q_0(z)$ in the smooth strips, the Lipschitz property gives
\[
         |\partial_z\Psi[h]|
       \le |D(\Psi(z,q_0(z)))[h]|+|Dq_0[h]|.
\]
Select first for $d\|\partial_z\Psi\|$ over all the open strips. On the large open cell where $q_0$ is smooth and stays in one strip, both $q_0(z)$ and $\Psi(z,q_0(z))$ are bounded smooth base functions. By \eqref{angslow} the supremum is $o(1)$. The supremum of $|\partial_z\Psi[V]|$ is therefore finite on a large set, and selecting anew within a factor two gives control by the same two functions formed with this new selection. Restrict the base so that $\sup_q d\|\partial_z\Psi\|\le1/(8K_0)$. On a lifted interval in an open band, $f(x(t))$ is locally absolutely continuous and both changes of level are smooth. Thus $\dot Z=\partial_z\Psi[w]+\mu\dot Q$ almost everywhere. Substituting $w=V+(w-V)$ and using \eqref{angglobal} gives
\[
 \dot Z\le -g/8+25\eta/48+\sup_q|\partial_z\Psi[V]|+\mathcal{A}_0/8 .
\]
We finally majorize all the error terms by a function $\mathcal{A}\ge \mathcal{A}_0$ controlled by $V$. In doing so we keep $\eta$ and $\Psi$ fixed.
\end{proof}

\Needspace{10\baselineskip}
\begin{lem}[Uniform integral estimate]\label{intervalestimate}
\resultbookmark{Lemma \thelem\space (Uniform integral estimate)}
There exist a large open base set $W$ and a constant $C_*$ such that for every compact lifted interval $I$ with $z(I)\subset W$ on which \eqref{angglobal} holds almost everywhere,
\[
                    \int_I(g+E_0+|\xi|_1)\dd t\le C_* .
\]
No restriction is imposed on the visits to the boundary levels.
\end{lem}
\begin{proof}
Let us examine the times at which $f$ coincides with one of the boundary levels $s_i(z)$ of Lemma~\ref{primitive}. Refine the pieces so as to be compatible with $f=s_i(z)$ and discard as before the lower-rank images. Write $T'\subset T$ and $N'$ for the new fiber tangent space and the new normal lifting, keeping $P$ and $g$ of the original piece.

On $f=s_i(z)$ the differential of $f$ vanishes on $T'$. Writing $\pi'$ for the weighted projection onto $T'$, Lemma~\ref{velocities} on the new and the original pieces gives at almost every visit
\[
 \xi+\mathsf{B}w=N'w+(\mathrm{Id}-\pi')\mathsf{B}w,\qquad
 g=|\pi(\xi+\mathsf{B}w)|_1 .
\]
In particular
\[
 g\le |N'V|_1+|\mathsf{B}V|_1+d(\|N'\|_1+\|\mathsf{B}\|_1)E_0 .
\]
Here the sections for $N'$ take values in the refined pieces over $f=s_i(z)$. On each large open cell of selection the bounded base functions are the coordinates of that section $\iota'$ and $N'=(\mathrm{Id}-\pi')D\iota'$ there. As in \eqref{angsel} first bound $d\|N'\|_1$ uniformly by $o(1)$ and then select for $|N'V|_1$. With \eqref{angglobal} the last term is $o(1)(g+\mathcal{A}_0)$. Absorb the term in $g$ and add the finitely many controls to $\mathcal{A}$ to obtain $g\le C \mathcal{A}$ at almost every such visit.

On this visit set $Z$ agrees with the bounded definable base function $Z_i(z)=\Psi(z,q(z,s_i(z)))$. Work on a large open cell where all $Z_i$ are smooth and include $|DZ_i V|$ in $\mathcal{A}$. By \eqref{angslow} and \eqref{angglobal},
\[
 |DZ_i w|\le |DZ_i V|+d\|DZ_i\|E_0\le C \mathcal{A}+o(1)g .
\]
Since $g\le C\mathcal{A}$ there, the derivative of $Z_i(z(t))$ is bounded above by $-g/8+C'\mathcal{A}$ almost everywhere on the visit set. These enlargements of $\mathcal{A}$ leave the primitive unchanged.

We claim that for every compact subinterval $[t_1,t_2]$ of $I$,
\[
                  Z(t_2)-Z(t_1)
               \le\int_{t_1}^{t_2}(-g/8+C \mathcal{A})\dd t ,
\]
where $Z(t)$ denotes the trace along the curve. To check integrability, restrict the large open cell so that $V,d,H$ and the functions in the controls are smooth there. On the compact image $z(I)$ their first derivatives are bounded and $d$ is bounded away from zero. Thus $\mathcal{A}$ is bounded and $E_0$ integrable. Moreover $g\le|\xi|_1+|\mathsf{B}w|_1\le\kappa_1|\xi|+C|DH\,w|$ almost everywhere by \eqref{anghorizontal} and \eqref{angmetric}, so $g$ is integrable as well. All these functions are measurable, since definable functions are piecewise continuous.

By continuity and strict ordering, every time has a neighborhood in which at most one level $s_i$ is met. Work in such a neighborhood, first between two visits $t_1,t_2$ to this level, and let $E$ be the closed set of intervening visits, including the endpoints. The absolutely continuous function $H_i(t)=Z_i(z(t))$ agrees with $Z(t)$ on $E$. Each component $(a,b)$ of the complement lies in an open band, where integration of the inequality of Lemma~\ref{primitive} and continuity at the endpoints give the claim on $[a,b]$. Now $Z(b)-Z(a)=H_i(b)-H_i(a)$, so these increments are absolutely summable. Applying the fundamental theorem of calculus to $H_i$ we get
\[
 Z(t_2)-Z(t_1)=\sum_{(a,b)}\big(Z(b)-Z(a)\big)+\int_E H_i'(t)\dd t .
\]
The two estimates give the claim. Integrate directly up to the first and from the last visit in the neighborhood. If there are no visits, integration on the open band suffices. A finite subdivision subordinate to these neighborhoods proves the inequality on any compact interval. We have assumed no absolute continuity of $Z$ across the visit set.

We include in $\mathcal{A}$ the controls for $\sup_y|NV|_1$ and $\sup_y|\mathsf{B}V|_1$. Integrating on $I$ and using \eqref{angglobal}, we obtain
\[
 \int_I g\dd t\le16\|Z\|_\infty+8C\int_I \mathcal{A}\dd t,\qquad
 \int_I E_0\dd t\le K_0\int_I(g+\mathcal{A})\dd t .
\]

For each $\varepsilon>0$ there is a further large open set on which all compact lifted intervals $I=[a,b]$ satisfy
\begin{equation}\label{angcontrol}
               \int_I \mathcal{A}\dd t\le C_0+\varepsilon\int_I |w-V|/d\dd t .
\end{equation}
Indeed, fix the final control $\mathcal{A}\le\sum_j a_j|DP_j V|$. By the decision property of $\mathcal F$ we can fix $\sigma_j\in\{-1,1\}$ with $|DP_j V|=\sigma_j DP_j V$ throughout one large open cell. On a smaller such cell require also $\sum_j a_j d\|DP_j\|\le\varepsilon$ by \eqref{angslow}. Thus
\[
 \begin{aligned}
 \int_I |DP_j V|\dd t
 &=\sigma_j\big(P_j(z(b))-P_j(z(a))\big)+\sigma_j\int_I DP_j(V-w)\dd t\\
 &\le 2\sup|P_j|+\int_I d\|DP_j\|E_0\dd t .
 \end{aligned}
\]
Multiplying by $a_j$ and summing inside the integral gives \eqref{angcontrol} with $C_0=2\sum_j a_j\sup |P_j|$ on the original common cell of definition. No sign of $DP_j w$ is prescribed.

Choose $\varepsilon<1/(2K_0(8C+1))$. Substitution gives
\[
 \int_I E_0\dd t\le 16K_0\|Z\|_\infty+
           K_0(8C+1)C_0+\tfrac12\int_I E_0\dd t .
\]
This bounds the integrals of $E_0,\mathcal{A},g$ independently of $I$. Finally, \eqref{anghorizontal} gives
\[
 |\xi|_1\le g+|NV|_1+|\mathsf{B}V|_1+d(\|N\|_1+\|\mathsf{B}\|_1)E_0
            \le C'(g+\mathcal{A})
\]
on a large open set, using \eqref{angsel} and \eqref{angglobal}. For $W$ take a large open cell in the intersection of the finitely many regions fixing smoothness, signs, uniform bounds and the chosen error tolerances. The resulting constant $C_*$ and $W$ apply to every interval in the statement.
\end{proof}

\medskip
\noindent\textit{Choosing the reference field.}
We record the part of the argument that will also be needed at repeated contacts with the center on page~\pageref{contacts}. Take any block of consecutive levels of Lemma~\ref{levels}. Assume that for each gap internal to the block the candidate condition of Lemma~\ref{midpoint} holds on a large set. Fix a representative $c_*$ of the block, put $V=V_{c_*}$ and write
\[
           \omega=\sum_{\text{internal gaps}}\Delta/d^2 ,
\]
with $\omega=0$ for a singleton. For each internal midpoint $c$ we have $|V_c-V|\le Cd\omega$. Indeed $c-c_*$ is a sum of signed gaps or half gaps and $|\nabla\Delta|\le C\Delta/d$ by the second part of \eqref{angslow}. Lemma~\ref{midpoint} controls each $\Delta/d^2$ by $V_c$. For every bounded function $P_\nu$ in these controls,
\[
 |DP_\nu V_c|\le |DP_\nu V|+C d\|DP_\nu\|\omega
                = |DP_\nu V|+o(1)\omega .
\]
Summing the finite list and absorbing the error gives control of $\omega$ by $V$ on a large open cell. At every point where a nearest level belongs to the block,
\[
        |f-c_*|\le\min_j|f-c_j|+d^2\omega .
\]
Lemmas~\ref{levels} and~\ref{baseestimate} therefore give \eqref{angglobal} with some $K_0,\mathcal{A}_0$ fixed for that block. Lemma~\ref{intervalestimate} applies on a single large open set to all lifted intervals staying in this range. For finitely many such blocks we can intersect the sets and take the largest constant.

\Needspace{6\baselineskip}
\phantomsection\label{proofangletube}
\begin{proof}[Proof of Theorem~\ref{angletube}]
Orient time towards the end, changing the signs of $f,D$ if necessary, and take $\mathcal F$ from the given base curve. Cut the ordered list at every midpoint at which $f$ is eventually strictly on one side. Each uncut midpoint is attained cofinally by continuity, hence satisfies the candidate condition by Lemma~\ref{midpoint}. On a common tail, the signs at the cuts put all nearest levels in one block. The preceding argument and Lemma~\ref{intervalestimate} bound $\int_I|\dot y|\dd t$ by $\kappa_1 C_*$ for every compact subinterval of a further tail. Exhaustion gives finite Euclidean length. In the ball case the limit may lie on the boundary of the ball.
\end{proof}

\Needspace{11\baselineskip}
\begin{cor}[A limiting secant]\label{fixed}
\resultbookmark{Corollary \thethm\space (A limiting secant)}
Let $a\in\R^n$ be the limit of a trajectory at one of its ends and assume that the trajectory is nonconstant arbitrarily close to this end. Then
\[
                       t\longmapsto \frac{x(t)-a}{|x(t)-a|}
\]
has finite length near the end. In particular, after translation or inversion, the secant in Theorem~\ref{normalbase} has a limit.
\end{cor}
\begin{proof}
We may assume $a=0$. Since two visits to the origin entail constancy in the intervening time interval, we have $z=|x|>0$ eventually. Observe that, whether or not $z$ is monotone, $z\to0^+$ implies both stability and eventual avoidance of any given finite set.

Let us apply Theorem~\ref{angletube} to the polar coordinates $\Theta(z,y)=zy$. Here $d(z)=z$, $M=M_0=1$ and $\mathsf{B}=0$. For any bounded definable function $P$, the limit of $zP'(z)$ at $0^+$ exists in the extended real line and is necessarily zero, as is readily seen by integration. Similarly, for $p$ definable and positive, an infinite limit of $zp'(z)/p(z)$ would imply that either $p$ or $1/p$ grows faster than any power of $1/z$. This proves \eqref{angslow} and the result follows. Observe that we have used neither Theorem~\ref{normalbase} nor the nonoscillation property.
\end{proof}

Let us now replace the point $a$ by the graph provided by Theorem~\ref{normalbase}. A difficulty arises immediately. Although $b$ is stable, adjoining to $b$ the distance of $x$ to the graph may destroy this property. The following result makes this observation precise.

\Needspace{14\baselineskip}
\begin{cor}[A necessary radial scale in all dimensions]\label{angscale}
\resultbookmark{Corollary \thethm\space (A necessary radial scale in all dimensions)}
Let $x$ be an unstable solution germ as in Theorem~\ref{normalbase}. Set $C(b)=b+\gamma(b)$ and $r=\dist(x,C(F))$. There exists a positive definable function $p$ on the base such that $R/p(b)$ has a finite, strictly positive cluster value. Moreover, on a tail, the projection $C(\beta)$ of $x$ onto $C(F)$ is unique and
\[
             r=(1+o(1))R,\qquad q(\beta)/q(b)\to1
\]
for each positive definable function $q$. Neither $r=0$ nor $r=q(\beta)$ can hold on a tail.
\end{cor}
\begin{proof}
Orient time towards the end, changing the signs of $f,D$ if necessary. Let us first justify the use of the projection. Fix an open definable set containing a tail of $b$ on which $C$ is smooth. By \eqref{normalseparation}, the ball of center $b$ and radius $4R$ eventually lies in this set. On this ball the derivative estimates of Theorem~\ref{normalbase} with factor $R$ are uniform. Indeed for each estimate only finitely many distances to sets of endpoints are involved, and these distances are multiplied by $1+o(1)$. Applying this observation to the entries of the bounded matrix $D\gamma$ and using the mean value theorem, we obtain uniformly
\[
                     R\|D^2\gamma\|=o(1),\qquad D\gamma=o(1).
\]
Consequently the Hessian of $z\mapsto |C(z)-x|^2/2$ on the ball is positive definite, the term involving $D^2\gamma$ being $o(1)$. Since every minimizer lies within distance $R$ of $b$, we obtain uniqueness and, by the implicit function theorem, smooth dependence of $\beta$ on $x$ locally. When $R=0$ the same argument applies, since at $z=b$ the Hessian is $I+D\gamma(b)^TD\gamma(b)$ and every minimizing base point for a nearby $x$ lies near $b$.

By orthogonality $\beta-b=D\gamma(\beta)^T(u-\gamma(\beta))$. Hence $|\beta-b|=o(R)$ and $r=(1+o(1))R$, with simultaneous vanishing. In particular for each definable set, $b$ and $\beta$ eventually belong to it simultaneously or both lie outside it and
\begin{equation}\label{angsepb}
                     r=o(\dist(\beta,Z))
\end{equation}
for each nonempty lower-dimensional definable base set $Z$. Integration of the uniform estimate for $D\log q$ on the segment $[b,\beta]$ yields $q(\beta)/q(b)\to1$.

Orthonormalizing the columns of $\binom{-D\gamma^T}{I}$ provides a normal frame $L$ tending to the canonical frame of $E$. For $r>0$ put $y=L(\beta)^T(x-C(\beta))/r$. By normality $|y|=1$, and the estimates on $\beta-b$, $D\gamma$ and $r$ give the following local coordinates, with a locally absolutely continuous lift on each positive interval,
\[
             x=\Theta(\beta,r,y)=C(\beta)+rL(\beta)y,
                 \qquad y=v/R+o(1).
\]
Set $z=(\beta,r)$, $J=DC$ and $K_yh=\pr_{\operatorname{im}J}(DL[h]y)$. For the coefficients in Theorem~\ref{angletube} we obtain
\[
 \mathsf{B}(h,a)=L^TDL[h]y,\quad
 M=\operatorname{diag}\big((J+rK_y)^T(J+rK_y),1\big),\quad
 M_0=\operatorname{diag}(J^TJ,1).
\]
Here $T_1=\mathrm{Id}$. Indeed $L^TDL[h]$ is skew-symmetric, so $\mathsf{B}(h,a)\perp y$, and $DL[h]y=K_y h+L\mathsf{B}(h,a)$. Orthogonality of the tangential and normal blocks gives the metric by squaring. We have $r\|DL\|\to0$ by \eqref{angsepb} applied to the endpoint sets for the entries of $L$. Work on the open region where $\|D\gamma\|<1$ and $r\|DL\|<1/2$. There $|(J+rK_y)h|\ge |h|/2$, so the metric and immersion conditions hold uniformly. Observe further that $J^TK_y$ is symmetric, as is seen by differentiating $J^TL=0$ and using the symmetry of $D^2C$. It follows that
\[
              |(M-M_0)(h,a)|\le C r |DL[h]|
\]
where the right-hand side involves the norm of the matrix $DL[h]$. Thus the entries of $L$ provide the map $H$ in \eqref{angmetric}.

If $r=d(\beta)>0$ on a tail, take $\beta$ alone as base variable. This amounts to adding $\nabla d\nabla d^T$ to both tangential blocks. By \eqref{angsepb} and the estimates of Theorem~\ref{normalbase} at $\beta$, we have $|\nabla d|=r\|D\log d\|=o(1)$ as well as \eqref{angslow}. On this chart with $r=d(\beta)$, the additional normal term $Dd[h]y$ is orthogonal to the angular velocity and to $L^TDL[h]y$, hence leaves $\mathsf{B}$ unchanged. Theorem~\ref{angletube} implies the convergence of $y$ and hence of $v/R$, contradicting Theorem~\ref{normalbase}. The latter also excludes $r=0$ on a tail.

Let us argue by contradiction and suppose that no positive definable function of $\beta$ is comparable to $r$ along a cofinal sequence. Assume first that $r$ is eventually positive. By continuity, for each positive definable $p$,
\[
                      r/p(\beta)\to 0\quad\text{or}\quad
                      r/p(\beta)\to+\infty .
\]
Cylindrical cell decomposition over $\beta$ gives stability of $(\beta,r)$ and eventual avoidance of every lower-dimensional definable set. In order to apply Theorem~\ref{angletube} with $d(z)=r$, we need only establish \eqref{angslow}.

Consider first the radial derivative. On the line through $(\beta,r)$ parallel to the $r$-axis, the endpoints occurring in the proof of Theorem~\ref{normalbase} are eventually at distance at least $r/2$ from $r$, which gives the estimate for logarithmic derivatives. Let $P$ be a bounded definable scalar function. Should $r|\partial_rP|$ fail to tend to zero, stability would give $r|\partial_rP|\ge\epsilon$ on a tail, with $\epsilon>0$ and $\partial_rP$ of constant sign. Use a cylindrical decomposition compatible with the domain of $P$, its smoothness and these signed derivative inequalities. The finite endpoints of the interval containing $r$ are definable functions of $\beta$. Thus for each fixed $K>1$ the entire interval $[r,Kr]$ eventually lies in this cell, where $P$ is bounded. Integrating, we get $|P(\beta,Kr)-P(\beta,r)|\ge\epsilon\log K$, an impossibility.

Consider next a coordinate $\beta_i$ and denote by $\widehat\beta$ the remaining coordinates. We claim that every finite definable endpoint $\alpha(\widehat\beta,r)$ on this coordinate line satisfies $r=o(|\beta_i-\alpha|)$. Otherwise by stability there exists $K_2>0$ such that eventually
\[
                |\beta_i-\alpha(\widehat\beta,r)|\le K_2 r .
\]
Partition the positive $r$-axis into intervals on which $\partial_r\alpha$ has constant sign and either $|\partial_r\alpha|\le 3K_2$ or $|\partial_r\alpha|>3K_2$. The germ lies in an open interval whose lower endpoint is $o(r)$ and whose upper endpoint divided by $r$ tends to infinity, by our assumption applied to the endpoints over $\widehat\beta$. In the first case the limit of $\alpha$ at the lower endpoint defines a graph over $\widehat\beta$ at distance at most $4K_2r$ from $\beta$, contradicting \eqref{angsepb}. In the second case the equation $\alpha(\widehat\beta,s)=\beta_i$ has a unique solution in this interval, lying in $[r/2,2r]$ by the mean value theorem. This gives a positive definable function of $\beta$ comparable to $r$, again a contradiction. Our claim follows. The coordinate estimates of Theorem~\ref{normalbase} now give \eqref{angslow}. Applying Theorem~\ref{angletube} leads as before to the convergence of $v/R$.

\phantomsection\label{contacts}
\emph{Repeated contacts.}
Suppose finally that $r=0$ cofinally. Times with $r>0$ also occur cofinally. For every positive definable $p$ we have $r=o(p(\beta))$. Otherwise, by continuity and the visits to zero, some fixed positive value of $r/p(\beta)$ would occur cofinally, contrary to our assumption.

Let $\mathcal F$ consist of the definable sets containing $(\beta(t),r(t))$ at all sufficiently late times with $r>0$. To verify the decision property decompose over $\beta$ with the zero section included. Over the open base cell of the stable $\beta$, all sufficiently late times with $r>0$ belong to the first open interval $0<r<e(\beta)$, with $e>0$ definable, truncating at $1$ if necessary. Thus $\mathcal F$ decides each definable test and contains no lower-dimensional set. For the radial derivative of a bounded function, if $r\partial_r P\ge\varepsilon$ at $\mathcal F$ after a possible change of sign, the inequality holds throughout such a first interval. Integrating between $r$ and $Kr$ as before gives a contradiction. All positive radial endpoints have ratio to $r$ tending to infinity. In the transverse argument above the branch over $\widehat\beta$ consequently has left endpoint zero and contains $[r/2,2r]$. Both the graph at zero and the inverse on a steep branch give the same contradictions. This proves \eqref{angslow} at $\mathcal F$ with $d=r$. The metric conditions have already been checked on the free-radius chart.

At contacts $C(\beta)\in U$, so stability of $\beta$ gives this membership eventually. For each such $\beta$ all sufficiently small spheres lie in $U$ and $f(C(\beta)+rL(\beta)y)$ converges uniformly in $y$ to $c_0^*(\beta)=f(C(\beta))$ as $r\downarrow0$. Choose a first interval over the large cell of $\beta$ where these spheres are admissible and the ordered levels of Lemma~\ref{levels} are smooth. For fixed $\beta$ each level $c_j$ tends to $c_0^*(\beta)$ since it lies in the closure of the fiber range. Refine once more for the signs of all $\partial_r c_j$. On the resulting first interval,
\[
           \operatorname{sign} \partial_r c_j(\beta,r)
                 = \operatorname{sign}(c_j(\beta,r)-c_0^*(\beta)).
\]
Indeed a strictly increasing branch lies above its limit, a decreasing one below it, and a constant one equals it. These signs are fixed simultaneously at $\mathcal F$.

Join consecutive levels precisely when the candidate condition of Lemma~\ref{midpoint} holds at $\mathcal F$. At every remaining midpoint all candidates satisfy $\dot q<0$ in $|q|\le1/4$ on a large set. Fix the blocks and the first level of each block as its representative. The argument preceding the proof of Theorem~\ref{angletube} supplies the fields, controls and large open sets of Lemma~\ref{intervalestimate} for \emph{all} the blocks. Intersect these sets with the sign and midpoint conditions before choosing any excursion. Thus $(\beta(t),r(t))$ belongs to this intersection at every sufficiently late time with $r(t)>0$.

On any sufficiently late component of $\{r>0\}$ the lift is defined. The comparisons at the separating midpoints are locally absolutely continuous. By Lemmas~\ref{velocities} and~\ref{crossing} each vanishes at most once and crosses only downwards. Hence the component splits into finitely many intervals in nonincreasing block order. On every compact subinterval of one of them a nearest level belongs to its block. Applying Lemma~\ref{intervalestimate} and exhausting the block interval gives, with a bound independent of the excursion,
\[
                \int \frac{|\dot r-V_r|}{r}\dd t\le C_* ,
                \qquad V_r=-\partial_r c_* ,
\]
by the radial block of $M_0$. This includes the case of a zero-dimensional sphere, for which $g=0$.

Choose an arbitrarily late excursion with $r=0$ at both ends, which is possible since one can take three arbitrarily late times in increasing order with $r=0$, $r>0$, $r=0$ and use the component containing the middle time. On the first block interval we necessarily have $V_r>0$. Indeed, otherwise, fixing an interior time $t_*$ and taking $t<t_*$ in this interval, we would have
\[
 \log r(t_*)-\log r(t)\le\int_t^{t_*}|\dot r-V_r|/r\dd t .
\]
As $t$ approaches the left endpoint the left-hand side tends to infinity while the right-hand side remains bounded. Similarly $V_r<0$ on the last block interval. The first representative is therefore strictly below $c_0^*$ and the last strictly above it. By the fixed signs, both comparisons hold at the same base point, for instance at any interior time of this excursion. This is impossible since the first representative is greater than or equal to the last. We have thus found a positive definable $p$ with $r/p(\beta)$ in a compact subinterval of $(0,+\infty)$ along a cofinal sequence. Pass to a subsequence and use $r=(1+o(1))R$ and $p(\beta)/p(b)\to1$ to conclude.
\end{proof}

\Needspace{19\baselineskip}
One may ask whether, for a given positive definable function $d$, the boundedness of the quotient $(u-\gamma(b))/d(b)$ entails its convergence. The following result gives an affirmative answer provided $d$ is sufficiently small with respect to the distances occurring in \eqref{normalseparation}.

\begin{thm}[Bounded rescaling]\label{bend}
\resultbookmark{Theorem \thethm\space (Bounded rescaling)}
Let $F\oplus E$ be an orthogonal decomposition into two nonzero subspaces, and let $x=b+u\to0$ be a solution germ, with $b\in F$, $u\in E$. Assume that $b$ is stable and eventually avoids every lower-dimensional definable subset of $F$. Let $\gamma:F\to E$ be definable and Lipschitz with $D\gamma(b)\to0$, and $d$ a positive definable function on the base satisfying
\[
           d(b)=o(\dist(b,Z))
 \quad\text{for every nonempty lower-dimensional definable }Z\subset F.
\]
If $|u-\gamma(b)|=O(d(b))$, then $(u-\gamma(b))/d(b)$ has a limit.
\end{thm}
\begin{proof}
We use the open-ball case of Theorem~\ref{angletube}. The main issue is the cross term in \eqref{angmetric}. We construct the metric and the lift before applying that theorem.

Set $C(z)=z+\gamma(z)$, $J=DC$, $G=J^TJ$ on an open set where $\gamma$ and $d$ are smooth and which contains a tail of $b$. As above let $L$ be an orthonormal frame of graph normals tending to the canonical frame of $E$. Set
\[
             U_d=JG^{-1}\nabla d,\qquad J^TU_d=\nabla d,\qquad L^TU_d=0.
\]
By the coordinate estimates in Theorem~\ref{normalbase}, applied with $d$ in place of $R$, we have $d\|DP\|\to0$ for every bounded definable $P$ and $d\|D\log p\|\to0$ for every positive definable $p$. In particular $|\nabla d|\to0$, whence $U_d\to0$. Restricting the open set so that $U_d$ is bounded, we obtain $d\|DU_d\|+d\|DL\|\to0$.

For any fixed $K_b>0$, the estimates with factor $d(b)$ hold uniformly on $|z-b|\le K_b d(b)$, by the separation from the finitely many sets of endpoints involved in each of them. Integrating first the estimate for $D\log d$ and then those for the entries of $D\gamma$ along segments, we obtain, uniformly on this ball,
\[
                        d(z)/d(b)\to1,\qquad D\gamma(z)\to0 .
\]

An obvious choice of coordinates would be $C(z)+d(z)L(z)y$. Unfortunately this introduces the term $D\log d[\dot z]\,y$ in the fiber equation. To eliminate this term we add a suitable tangential correction to the normal displacement. More precisely, set
\begin{align*}
 \chi(z,y)&=-\frac{|y|^2}{1+\sqrt{1-|U_d(z)|^2|y|^2}},\\
 K(z,y)&=L(z)y+\chi(z,y)U_d(z),\\
 \Theta(z,y)&=C(z)+d(z)K(z,y).
\end{align*}
Here $y$ varies in a fixed open ball centered at zero with radius larger than $3+\sup |u-\gamma(b)|/d(b)$ on a tail. Fix a slightly larger closed ball and restrict the open base set so that the radicand exceeds $1/2$ throughout this closed ball. Construct the geometric map there before restricting to $\Theta^{-1}(U)$. The choice of $\chi$ ensures that
\[
           J^T K=\chi\nabla d,\qquad |K|^2=-2\chi.
\]
Writing $U_0=J+K(\nabla d)^T$ and $D_{\rm v}=D_y K$, we deduce
\begin{equation}\label{bendid}
 U_0^T U_0=G,\qquad U_0^T D_{\rm v}=0,\qquad
 U_0^T D_zK=\chi D^2d-\ip{K}{D^2 C}.
\end{equation}
The last equality follows by differentiating $J^TK=\chi\nabla d$ with respect to $z$ and observing that $K^TD_zK=-D_z\chi$. In particular $U_0^TD_zK$ is symmetric. Observe also that $T_1=D_{\rm v}^TD_{\rm v}$ tends uniformly to the identity.

Let us check that these coordinates can actually be used along the trajectory. Consider
\[
       \Phi_b(h,y)=
       \frac{\Theta(b+d(b)h,y)-C(b)}{d(b)} .
\]
Since $D_z\Theta=U_0+dD_zK$ and $D_y\Theta=dD_{\rm v}$, our uniform estimates imply that $\Phi_b$ converges in $C^1$ to $(h,y)\mapsto h+y$ on the product of $\{|h|\le2\}$ with the closed fiber ball. Identifying $F\times E$ with the ambient space, write $\Phi_b(v)=v+\mathcal E_b(v)$, $v=(h,y)$, and set $v_0=(0,(u-\gamma(b))/d(b))$. As soon as $\sup|\mathcal E_b|,\sup\|D\mathcal E_b\|<1/2$, the mapping $v\mapsto v_0-\mathcal E_b(v)$ is a contraction of the closed unit ball centered at $v_0$ into its interior. Its fixed point satisfies $|v-v_0|=o(1)$.

By continuity the local inverse given by the implicit function theorem remains in the interior of the neighboring balls. Uniqueness thus yields a locally absolutely continuous lift $(z,y)$ with $z=b+d(b)h$. Since $d(b)$ is negligible compared with the distance to each definable boundary, $z$ has the same eventual memberships as $b$. The estimates above give \eqref{angslow} at $z$.

Finally set $D_0=D_zK$ and $\Pi=D_{\rm v} T_1^{-1}D_{\rm v}^T$. Completing the square in the expression of the metric and using \eqref{bendid} gives
\[
 \mathsf{B}=T_1^{-1}D_{\rm v}^T D_0,\qquad M_0=G,\qquad
 M=G+2d\,U_0^T D_0+d^2 D_0^T(I-\Pi)D_0 .
\]
The function defining $\chi$ has bounded derivatives with respect to $U_d,y$ on the larger ball for $|U_d|$ small. Thus $d\|D_0\|\le Cd(\|DL\|+\|DU_d\|)=o(1)$ uniformly there. Shrink the open base set containing the lifted tail so that $\|D\gamma\|<1$, $|U_d|$ and $d(\|DL\|+\|DU_d\|)$ are sufficiently small. Then $M$ and $T_1$ have uniform positive lower and finite upper bounds on the entire ball. This also proves immersivity there. It is at this point that the symmetry in \eqref{bendid} is useful. The two mixed terms coincide, so that for each direction $w$ we have
\[
 |\mathsf{B}w|+d^{-1}|(M-M_0)w|
     \le C_2|D_0w|
     \le C_3\big(|DL[w]|+|DU_d[w]|\big).
\]
Thus \eqref{angmetric} holds with the entries of $L,U_d$ as bounded definable functions. The bound for $\mathsf{B}$ holds also in $|\cdot|_1$ by uniform norm equivalence. The large sets here are those containing a tail of $z$, with the same memberships as $b$. The restricted chart has nonempty fibers there because it contains the lift. Theorem~\ref{angletube} gives finite length of $y$ on a tail. Since $y-(u-\gamma(b))/d(b)\to0$, the conclusion follows.
\end{proof}

\Needspace{10\baselineskip}
\section{One annulus suffices}\label{annulus}

By Corollary~\ref{angscale} the quotient $R/p_0(b)$ has a finite positive cluster value for some positive definable function $p_0$. The curve might still leave every tube of radius $Bp_0(b)$ and return to a smaller one. We seek a scale $q$ for which $R/q(b)$ retains a positive cluster value and remains bounded. We shall estimate the cost of crossing a single annulus. To compare two such crossings we shall also need an ordering of the levels which persists above the annulus and a comparison which extends below it. An example on page~\pageref{twoscales} illustrates the levels and the signs of the radial velocities in dimension three.

We keep the assumptions and notation of Corollary~\ref{angscale}. Thus $C(\beta)$ is the nearest point to $x$ on the graph, $r=|x-C(\beta)|$ and $L$ is the orthonormal frame of the normal space. We orient time towards the end $\tau$, changing the signs of $f,D$ if necessary. Recall that $\beta$ is stable and eventually avoids any given lower-dimensional definable subset of $F$.

A \emph{scale} is a positive definable function of the base point, defined at least on a definable set containing $\beta$ eventually. We suppress the argument $\beta=\beta(t)$ when there is no ambiguity. A scale $q$ is \emph{lower} if $\limsup r/q=+\infty$ and \emph{upper} otherwise. Up to Proposition~\ref{comparison} we assume that
\begin{equation}\label{dichotomy}
                  r=o(q)\quad\text{for every upper scale }q .
\end{equation}
This holds if the desired conclusion fails, since $r=(1+o(1))R$ and $q(\beta)/q(b)\to1$. In particular $p_0$ is lower. Every lower scale $l$ satisfies $l=o(q)$ for every upper scale $q$. Indeed $l/q$ has a limit by stability of $\beta$, and this limit is zero along a sequence on which $r/l\to+\infty$.

\medskip
\noindent\textit{Preparation of the exterior comparisons.}
Allow $s$ to vary independently of the trajectory and put
\[
 z=(\beta,s),\qquad \Theta_{\rm ext}(z,y)=C(\beta)+sL(\beta)y,\qquad
 f_{\rm ext}=f\circ\Theta_{\rm ext},\qquad |y|=1 .
\]
Work over the open set where $C,L$ are smooth, $\|D\gamma\|<1$, $0<s<1$ and $s\|DL\|<1/2$, retaining only the points mapping into $U$. These base conditions hold eventually at $s=r$ whenever $r>0$, by Corollary~\ref{angscale}. Set $J=DC$, $G=J^TJ$ and $M_0=\operatorname{diag}(G,1)$. The metric computation of that corollary applies with $s$ in place of $r$. Indeed, for $K_yh=\pr_{\operatorname{im}J}(DL[h]y)$ we have
\[
 |(J+sK_y)h|\ge |h|-s\|DL\||h|\ge |h|/2 .
\]
The base block $M=\operatorname{diag}((J+sK_y)^T(J+sK_y),1)$ and $M_0$ are thus uniformly bounded together with their inverses. Symmetry of $J^TK_y$ gives
\[
 \big| (M-M_0)(h,u)\big|
 \le s(2\|J\|+s\|K_y\|)|K_yh|,\qquad
 |L^TDL[h]y|\le |DL[h]|.
\]
This verifies \eqref{angmetric} with $d=s$ and the entries of $L$ as $H$.

Before choosing any annulus, apply the piece and level constructions of Lemmas~\ref{velocities} and~\ref{levels} with parameter $z$. They use only definable decompositions and choices at this stage. Partition the base into finitely many definable sets, recording the domain, empty fibers, the exceptional images of lower rank and the cells with smooth ordered levels $c_1<\cdots<c_N$. The number of levels may for now depend on the cell. On each regular cell with nonempty fibers include in the partition the truth or failure, for each $1\le k<N$, of the test
\begin{equation}\label{descend}
 \frac14\le Q_k\le\frac34\quad\Longrightarrow\quad
 \dot Q_k<0\quad\text{for every exterior candidate},\qquad
 Q_k=\frac{f_{\rm ext}-c_k}{c_{k+1}-c_k}.
\end{equation}
Here the dot denotes the differential on the piece applied to its candidate velocity. This is a definable test on $z$, with the angular point quantified over the entire admissible fiber. Subsequent base subdivisions restrict these functions without changing the pieces used to define the candidates.

\Needspace{10\baselineskip}
\begin{lem}[A single exterior strip]\label{strip}
\resultbookmark{Lemma \thelem\space (A single exterior strip)}
There exist a lower scale $p$ with $\liminf r/p<+\infty$ and one open cell of a cylindrical decomposition compatible with the above partition such that, for every fixed $B>2$, the whole strip
\begin{equation}\label{exteriorstrip}
                         2p\le s\le\max(Bp,r)
\end{equation}
lies over $\beta$ in that cell eventually. On that cell the angular fibers are nonempty, the levels are smooth and the truth value of each test~\eqref{descend} is constant.
\end{lem}
\begin{proof}
Use $s$ as last coordinate and include the graphs of $p_0$ and $1$. Fix the open cell containing $\beta$ eventually in the induced decomposition of $F$. All the finite positive endpoints are now ordered scales. Let $p$ be the greatest lower scale \emph{in this finite list}. Since $p\ge p_0$, the cluster value for $r/p_0$ gives $\liminf r/p<+\infty$. The endpoint $1$ is upper since $r\to0$, so there is a next endpoint $q$ above $p$. It is upper. Both $Bp$ and $r$ are $o(q)$ for each fixed $B$, proving the inclusion in the cell $p<s<q$.

The cell is open in $F\times\R$ and thus avoids the lower-dimensional exceptional images included in the decomposition. Since $p$ is lower, $r>2p$ cofinally. At those times, sufficiently near $\tau$, $s=r$ belongs to the cell and $x$ gives a point in its fiber. The domain and nonemptiness tests are constant on the cell. This proves the remaining assertions.
\end{proof}

Fix $p$ and this cell for the rest of the proof. In particular $N$ is now fixed. Two regions will play different roles. The exterior test \eqref{descend} has already been decided on the whole cell. The integral bounds, on the other hand, will be needed only on a fixed closed annulus in this cell.

We say that a property of $z$ holds \emph{at $\OT$} if its truth set $W$ satisfies
\[
 \exists A>2\quad\forall B>A\quad\exists t_0<\tau\quad
 \forall t\in(t_0,\tau)\quad
 \{\beta(t)\}\times[Ap,Bp]\subset W .
\]
Here $p=p(\beta(t))$ and $t_0$ belongs to the time interval of the germ. Increasing $A$ preserves this assertion, so finitely many such properties hold simultaneously. For $H=o(1)$ at $\OT$ the displayed quantifiers apply to $|H|<\varepsilon$ for each $\varepsilon>0$, with $A$ allowed to depend on $\varepsilon$. For $H=O(1)$ there is one constant bounding $|H|$ before $A$ and $B$ are chosen. Uniform estimates on fibers quantify over every admissible $y$ at each such $z$. Denote by $\OT$ the family of definable sets $W$ satisfying the display.

\Needspace{10\baselineskip}
\begin{lem}[Definable tests at a free radius]\label{freeradius}
\resultbookmark{Lemma \thelem\space (Definable tests at a free radius)}
For each definable set $S\subset F\times(0,+\infty)$ exactly one of $S$ and its complement belongs to $\OT$. No lower-dimensional set belongs to $\OT$. For definable mappings $P$ and functions $h$ on sets in $\OT$ one has at $\OT$
\begin{equation}\label{annbounds}
 s\|DP\|=o(1)\quad(P\text{ bounded}),\qquad
 s\|D\log h\|=O(1)\quad(h>0).
\end{equation}
\end{lem}
\begin{proof}
Make a cell decomposition in $\lambda=s/p$ over $\beta$ compatible with $S$ in these coordinates. Over the open base cell containing $\beta$ eventually, each endpoint has an extended limit by stability. Choose $A>2$ above all finite limits. For each fixed $B>A$, endpoints tending to $+\infty$ eventually exceed $B$ and the others are below $A$. Thus $[A,B]$ lies eventually in one and the same open cell, independent of $B$. This proves both set assertions, since a lower-dimensional set cannot contain such a cell. In particular for any finite list of definable choices made on sets in $\OT$ we may work on a single open cell in $\OT$ where they are smooth. Its upper endpoint in $\lambda$ tends to infinity, though it may be finite at each $\beta$. Comparison with constants gives an extended limit at $\OT$ for every definable scalar.

For every scale $q$, stability gives either $q=O(p)$ or $p=o(q)$. In the first case $q/s\to0$ at $\OT$ by increasing $A$, and in the second $s/q\to0$ there since $s/q\le Bp/q$ for each fixed $B$. For each nonempty lower-dimensional definable $Z\subset F$, $\dist(\beta,Z)$ is an upper scale by \eqref{angsepb}. Consequently
\[
                     s=o(\dist(\beta,Z))\quad\text{at }\OT .
\]
In particular $s\to0$, so all coordinate estimates can be made in a fixed bounded box.

Consider the $s$ derivative of one bounded component $P$. If $s\partial_sP$ does not tend to zero, the decision property and a change of sign give $\partial_sP\ge\varepsilon/s$ at $\OT$ for some $\varepsilon>0$. Choose $A$ for this inequality and smoothness. Integration at fixed $\beta$ from $Ap$ to $Bp$ would give $2\sup |P|\ge\varepsilon\log(B/A)$ for every $B>A$, an impossibility. For the logarithmic derivative, use the coordinate intervals of the proof of Theorem~\ref{normalbase}, on which the derivative has fixed sign and monotone modulus. The distance $l$ to the endpoint in the direction of nondecreasing modulus satisfies $l|\partial_s h|/h\le C$ by polynomial boundedness. Every positive endpoint is a scale, hence is $o(s)$ or has ratio to $s$ tending to infinity. Thus $l\ge s/2$ at $\OT$, as required.

In a direction $\beta_i$ let $\alpha(\widehat\beta,s)$ be a finite endpoint of the corresponding coordinate interval, with $\widehat\beta$ denoting the other base coordinates. We claim that $s=o(|\alpha-\beta_i|)$ at $\OT$. Otherwise $|\alpha-\beta_i|\le Ks$ there for some $K>0$. Decompose the positive $s$-axis over $\widehat\beta$ on the domain of $\alpha$ into cells of smoothness, fixing the sign of $\partial_s\alpha$ and distinguishing $|\partial_s\alpha|\le3K$ from $|\partial_s\alpha|>3K$. We may fix an open branch at $\OT$. Each positive finite endpoint of the branch is a scale upon composition with $\beta\mapsto\widehat\beta$. The left endpoint is therefore $o(s)$ and the branch contains $[s/2,2s]$ at $\OT$.

In the first case the limit of $\alpha$ at the left endpoint is finite and defines a function of $\widehat\beta$ alone. The graph of this function has smaller dimension in $F$ and passes within $4Ks$ of $\beta$, contradicting the distance estimate above. In the second case the values of $\alpha$ at $s/2$ and $2s$ lie strictly on opposite sides of $\beta_i$, by integration of the signed derivative. The unique root of $\alpha(\widehat\beta,\cdot)=\beta_i$ on the fixed branch defines a scale on its domain, which contains $\beta$ eventually. This scale lies between $s/2$ and $2s$ at $\OT$, again impossible. This proves the claim. The bounds $l|\partial_iP|\le2\sup|P|$ and $l|\partial_i h|/h\le C$ from the same coordinate argument now give \eqref{annbounds}.
\end{proof}

\medskip
\noindent\textit{Classes of levels.}
We can now use Section~\ref{normalangular} with the family $\mathcal F=\OT$ and $d=s$. Lemma~\ref{freeradius} gives \eqref{angslow} and the exterior chart satisfies \eqref{angmetric} on the cell of Lemma~\ref{strip}. A nonnegative function is controlled by $V$ at $\OT$ if it is bounded there by a sum
\[
                  S(V)=\sum_\nu a_\nu|DP_\nu V|
\]
with finitely many bounded definable scalar functions $P_\nu$ on a common open set in $\OT$ and constants $a_\nu\ge0$. For two fields $V,V^{\prime}$ and any such fixed sum,
\[
 |S(V)-S(V')|\le \left(\sum_\nu a_\nu s\|DP_\nu\|\right)\frac{|V-V'|}{s}
                 =o(1)\frac{|V-V'|}{s}
                 \quad\text{at }\OT .
\]
Set $V_i=-M_0^{-1}\nabla c_i$ and put $i\sim j$ if
\[
                  D_{ij}=\frac{|c_i-c_j|}{s^2}
                    \quad\text{is controlled by }V_i\text{ at }\OT .
\]

\Needspace{6\baselineskip}
\begin{lem}[Order of the classes]\label{order}
\resultbookmark{Lemma \thelem\space (Order of the classes)}
The relation $\sim$ is an equivalence relation whose classes consist of consecutive indices. For every gap between classes, \eqref{descend} holds eventually at $s=r$ whenever $r\ge2p$.
\end{lem}
\begin{proof}
For $i\ne j$ apply \eqref{annbounds} to the positive function $|c_i-c_j|$. Since $M_0^{-1}$ is bounded we obtain
\begin{equation}\label{annfields}
                             |V_i-V_j|\le CsD_{ij}.
\end{equation}
Thus $D_{ij}\le S(V_i)$ implies $D_{ij}\le S(V_j)+o(1)D_{ij}$. Absorption gives symmetry. If also $D_{jk}\le S'(V_j)$, then
\[
 D_{ik}\le D_{ij}+S'(V_i)+o(1)D_{ij},
\]
giving transitivity. Reflexivity is immediate. For $i<j<k$, $D_{ij}\le D_{ik}$ gives $i\sim j$ whenever $i\sim k$.

Suppose that \eqref{descend} fails at $\OT$ for a separating gap $\Delta=c_{k+1}-c_k$. On a set in $\OT$ every fiber then contains a candidate with $|Q_k-1/2|\le1/4$ and $\dot Q_k\ge0$. For $c=(c_k+c_{k+1})/2$ we have $(f_{\rm ext}-c)/\Delta=Q_k-1/2$. The distance to every level is at least $\Delta/4$, including at either edge of the band. Lemma~\ref{midpoint} gives control of $\Delta/s^2$ by $V_c=(V_k+V_{k+1})/2$. By \eqref{annfields}, replacing $V_c$ by $V_k$ costs $o(1)\Delta/s^2$. Absorption would give $k\sim k+1$.

Thus \eqref{descend} holds at $\OT$. This test was included in the partition \emph{before} $p$ was fixed, so it holds throughout the cell containing \eqref{exteriorstrip}. In particular it holds at $s=r$ even when $r>Bp$. Only the tests fixed in that partition are transferred in this way.
\end{proof}

Choose a representative $i$ in each class and call it class $i$. Cut each separating gap at $c_k+\theta_k(c_{k+1}-c_k)$, where $\theta_k\in[1/3,2/3]$ will be fixed later. The range of a class is the closed interval between its two neighboring cuts, unbounded on the appropriate side for an extreme class. Its \emph{enlarged range} uses $1/3$ at the lower cut and $2/3$ at the upper one. With a single class the range is the real line.

\Needspace{12\baselineskip}
\begin{lem}[Uniform integral bound in one class]\label{classbound}
\resultbookmark{Lemma \thelem\space (Uniform integral bound in one class)}
There exist an open set $W\in\OT$ and a constant $C_1$ with the following property. On any sufficiently late interval $I$ with $r>0$, $(\beta,r)\in W$ and $f(x)$ in the enlarged range of class $i$ throughout $I$, one has
\begin{equation}\label{classcost}
                   \int_I(g+E_i)\dd t\le C_1,\qquad
                   E_i=\frac{|w-V_i|}{s},
                   \quad s=r,\quad w=(\dot\beta,\dot r).
\end{equation}
The same bound works for every class and every choice of the cuts.
\end{lem}
\begin{proof}
Write $\mathcal C_i$ for the indices in class $i$. On its enlarged range,
\[
 \min_{j\in\mathcal C_i}|f_{\rm ext}-c_j|\le 2\min_j|f_{\rm ext}-c_j|.
\]
Indeed if a nearest level is outside the class, the value lies in a neighboring gap at distance at least a third of its width from the outside endpoint and at most two thirds from the inside endpoint. Thus \eqref{angcent} gives
\[
 \frac{|f_{\rm ext}-c_i|}{s^2}
     \le 2Cg+\sum_{j\in\mathcal C_i}D_{ij}.
\]
Each summand is controlled by $V_i$. By \eqref{angbase} with $c=c_i$, there are a constant $K_i\ge1$ and a function $\mathcal{A}_i$ controlled by $V_i$ such that
\[
               |w-V_i|/s\le K_i(g+\mathcal{A}_i)
\]
for every candidate in this range on a set in $\OT$.

Apply Lemma~\ref{intervalestimate} with $V=V_i$, $K_0=K_i$, $\mathcal{A}_0=\mathcal{A}_i$ on the exterior chart, retaining the whole admissible angular fiber for its level construction. The range restriction enters only through the last inequality. To see the uniformity explicitly, the primitive and the finitely many bounded functions $P_\nu$ in the final control of that lemma are chosen on sets in $\OT$. They admit common bounds there. With the coefficients $a_\nu$ fixed, the signs of $DP_\nu V_i$ are fixed on a further set in $\OT$ by Lemma~\ref{freeradius}. For any prescribed $\varepsilon>0$, require also $\sum_\nu a_\nu s\|DP_\nu\|\le\varepsilon$ there. Thus the integrated error in \eqref{angcontrol} is bounded by
\[
         2\sum_\nu a_\nu\sup |P_\nu|+\varepsilon\int_I E_i\dd t .
\]
The tolerance needed for absorption is fixed by the constants of Lemma~\ref{intervalestimate}. All these tests, including the bounds for the original and the refined lifts, hold on a common open set $W_i\in\OT$. This gives one constant for every compact lifted interval in $W_i$ satisfying the velocity inequality.

On sufficiently late compact intervals with $s=r>0$ the actual lift is absolutely continuous by Corollary~\ref{angscale}, and its velocity is a candidate almost everywhere by Lemma~\ref{velocities}. Intersect the sets $W_i$ and take the maximum of the finitely many bounds. Exhaustion gives \eqref{classcost} on arbitrary intervals. In particular there exists $A_{\min}>2$ such that, for every fixed $B>A_{\min}$, the same $W$ contains all $(\beta,s)$ with $A_{\min}p\le s\le Bp$ on a tail depending on $B$. The bound $C_1$ has already been fixed.
\end{proof}

For the variation of $\log(s/p)$ put
\[
 \ell=Dp/p,\qquad a=s\ell,\qquad
 \Lambda_i=(V_i)_s/s-\ell[(V_i)_\beta] .
\]
Thus $\Lambda_i$ is the derivative of $\log(s/p)$ in the direction $V_i$. Since $p$ depends only on $\beta$, the coordinate estimates in Theorem~\ref{normalbase} yield $|a|\le Cs/\dist(\beta,Z)=o(1)$ at $\OT$ for a lower-dimensional set $Z$ of endpoints. Fix the sign of each $\Lambda_i$ at $\OT$ by Lemma~\ref{freeradius}. Call two representatives $i>j$ an \emph{opposite pair} if $\Lambda_i>0>\Lambda_j$ at $\OT$.

\Needspace{8\baselineskip}
\begin{lem}[Separation of opposite velocities]\label{opposite}
\resultbookmark{Lemma \thelem\space (Separation of opposite velocities)}
For each opposite pair $i>j$ there is an index $j\le k<i$ separating two classes such that at $\OT$ the gap $\Delta=c_{k+1}-c_k$ satisfies $c_i-c_j\le N\Delta$ and
\begin{equation}\label{oppositesigns}
|\Lambda_i|+|\Lambda_j|=|\Lambda_i-\Lambda_j|
                     \le C\Delta/s^2.
\end{equation}
\end{lem}
\begin{proof}
Take a largest gap between $c_j$ and $c_i$. Its index $k$ can be fixed at $\OT$ since Lemma~\ref{freeradius} decides the finitely many width comparisons. Summing the widths gives $|c_i-c_k|\le c_i-c_j\le(i-j)\Delta\le N\Delta$. Were $k\sim k+1$, $\Delta/s^2$ would be controlled by $V_k$. Replacing $V_k$ by $V_i$ costs $o(1)\Delta/s^2$ by \eqref{annfields}. Absorbing the error would give control of $D_{ij}$ by $V_i$, contrary to the choice of distinct classes. Finally,
\[
 |\Lambda_i-\Lambda_j|
 \le(1+|a|)|V_i-V_j|/s\le 2CN\Delta/s^2
\]
by \eqref{annfields} and $|a|\le1$. The opposite signs give the equality.
\end{proof}

Fix one such gap per opposite pair. Only separation and the two bounds of Lemma~\ref{opposite} will matter below.

\medskip
\noindent\textit{The interior of the tube.}
Two visits to the annulus may be separated by a visit to the graph, where the angular coordinate is undefined. We extend the comparison $Q_k-\theta_k$ across the intervening ball. The cut must agree with the exterior cut on the sphere and keep a strictly negative derivative near its zeros.

Keep $z=(\beta,s)$ free for the moment. For each fixed $A$, the graph $s=Ap(\beta)$ has tangent vectors
\[
           \I h=(h,ah),\qquad a=s\,Dp/p.
\]
Write $D_*P=DP\,\I$ for functions of $z$, keeping $y$ fixed if present. In particular $D_*(s/p)=0$. Set $G_1=G+a^Ta$, $U_1=JG^{-1}a^T$ and, for $|y|<2$,
\[
 \chi=\frac{1-|y|^2}{1+\sqrt{1+|U_1|^2(1-|y|^2)}},\qquad
 K=Ly+\chi U_1,\qquad \Theta=C+sK.
\]
On $|y|=1$ the correction vanishes. We keep the geometric map on $|y|<2$ and prepare the candidates only on $|y|\le3/2$ with $\Theta(z,y)\in U$. This gives room on both sides of the sphere. The variables $(z,y)$ have one dimension more than the ambient space. We use them for definable selection, but compute velocities and test the equation only in directions $(\I h,\xi)$. We call the solutions of the resulting tangential equations, specified below, \emph{interior candidates}.

\Needspace{10\baselineskip}
\begin{lem}[Interior descent]\label{interior}
\resultbookmark{Lemma \thelem\space (Interior descent)}
For each separating gap one can choose $\theta_k\in(1/3,2/3)$ and, simultaneously for all the gaps, $\delta\in(0,1/12)$ with the following property. For any gap fixed after Lemma~\ref{opposite}, put
\[
     \Delta=c_{k+1}-c_k,\qquad m=c_k+\theta_k\Delta,\qquad
     q=(f\circ\Theta-m)/\Delta .
\]
At $\OT$ every interior candidate with $|q|<\delta$ satisfies $\dot q<0$.
\end{lem}
\begin{proof}
\emph{The restricted metric.}
The identity $2\chi+|U_1|^2\chi^2=1-|y|^2$ gives $|K|^2=1-2\chi$, and $J^TK=\chi a^T$. Put
\[
        U_0=J+Ka,\qquad D_{\rm v}=D_yK,\qquad D_1=D_*K .
\]
Then $D\Theta(\I h,\xi)=U_0h+s(D_1h+D_{\rm v}\xi)$. The two identities for $K$ and their derivatives give
\[
 U_0^TU_0=G_1,\qquad U_0^TD_{\rm v}=0,\qquad
 U_0^TD_1=\chi D_*(a^T)-\ip{K}{D^2C}.
\]
Indeed $K^TD_1=-D_*\chi$ cancels the term $a^TD_*\chi$ in $J^TD_1$. The last matrix is symmetric since $D_*(a^T)=(s/p)D^2p$.

Since $L^TD_{\rm v}=\mathrm{Id}$, the matrix $T_1=D_{\rm v}^TD_{\rm v}$ is positive definite. Set $|v|_1^2=v^TT_1v$ and $\Pi=D_{\rm v}T_1^{-1}D_{\rm v}^T$. Completing the square gives
\begin{align*}
 |D\Theta(\I h,\xi)|^2&=h^TMh+s^2|\xi+\mathsf{B}_*h|_1^2,\\
 \mathsf{B}_*&=T_1^{-1}D_{\rm v}^TD_1,\\
 M&=G_1+2sU_0^TD_1+s^2D_1^T(\mathrm{Id}-\Pi)D_1 .
\end{align*}
In fact $U_1=o(1)$ at $\OT$. On the open set where $|U_1|^2<1/6$ the radicand exceeds $1/2$ throughout the ball. There $D_{\rm v}=L+o(1)$ at $\OT$, uniformly in $y$, and
\[
   |D_1h|\le C\big(|D_*L[h]|+|D_*U_1[h]|\big).
\]
Since $\|\I\|$ is bounded at $\OT$, \eqref{annbounds} applied to the bounded entries of $L,U_1$ on this set gives $s\|D_1\|=o(1)$ uniformly. Thus $T_1,M,G_1$ tend to the identity. We retain the definable base region where all three matrices lie between $\tfrac12\mathrm{Id}$ and $2\mathrm{Id}$ throughout the ball. By symmetry of $U_0^TD_1$ the two mixed terms act in the same way on $h$, so
\[
              |\mathsf{B}_*h|+s^{-1}|(M-G_1)h|\le C|D_1h|.
\]

\emph{The restricted equations.}
Write $f_{\rm in}=f\circ\Theta$ and decompose $\{(z,y):|y|\le3/2,\ \Theta(z,y)\in U\}$ over this base region into smooth definable pieces compatible with $|y|=3/2$ and refining the inverse images of the manifolds in Lemma~\ref{pairing}. Arrange constant rank over $z$ and delete the images of rank less than $\dim F+1$, which are avoided at $\OT$ by Lemma~\ref{freeradius}. On each remaining piece $S$ let $T$ be its vertical tangent space and $\pi$ the $T_1$-orthogonal projection onto $T$. For every $h$, submersivity gives a lift $(\I h,\tau)$ tangent to $S$. Its vertical component is unique modulo $T$. Put
\[
 N_*h=(\mathrm{Id}-\pi)\tau,\qquad
 D_{N_*}\varphi[h]=d(\varphi|_S)(\I h,N_*h).
\]
Define $P\in T$ by $s^2\ip{P}{v}_1=df_{\rm in}(0,v)$ for $v\in T$, and put $g_{\rm in}=|P|_1$.

A candidate is a tangent vector $(\I h,\xi)$ satisfying
\[
 df_{\rm in}(\I h',\tau)
   =-\ip{D\Theta(\I h,\xi)}{D\Theta(\I h',\tau)}
      \qquad\big((\I h',\tau)\in T_{(z,y)}S\big).
\]
This is the pullback of \eqref{pair} when $x$ solves \eqref{D} and a lift with $s/p$ constant has velocity $(\I h,\xi)$ tangent to $S$. Testing first against $(0,v)$ gives $\pi(\xi+\mathsf{B}_*h)=-P$. Also $\xi-N_*h\in T$, whence, with $\mathcal B_*=N_*+(\mathrm{Id}-\pi)\mathsf{B}_*$,
\[
             \xi=N_*h-P-\pi \mathsf{B}_*h,\qquad
             \xi+\mathsf{B}_*h=\mathcal B_*h-P .
\]
Testing against $(\I h',N_*h')$ now gives, identifying covectors with columns,
\[
 D_{N_*}f_{\rm in}=-M_{\rm eff}h+s^2\mathsf{B}_*^TT_1P,\qquad
 M_{\rm eff}=M+s^2\mathcal B_*^TT_1\mathcal B_* .
\]
These two kinds of tests span the restricted tangent space. Since $M_{\rm eff}\ge M$, they determine one definable candidate at every point. The dot in the statement denotes differentiation on $S$ along this candidate.

This argument includes the pieces contained in $|y|=3/2$. On such a piece $T\subset y^\perp$ and each lift has $\tau\in y^\perp$. The same two tests suffice. These pieces enter the preparation on the closed ball only. The inverse constructed in Lemma~\ref{continuation} takes its values in $|y|<3/2$.

\emph{Choosing the cut.}
Apply the vertical assertion of Lemma~\ref{levels} on these pieces with scale $s$ and metric $T_1$. Only vertical derivatives are involved here. For instance, a smooth section $\iota$ of the potential levels $u$ on one piece satisfies $1=s^2\ip{P}{\partial_u\iota}_1$. The fiber is nonempty at $\OT$ since it contains the admissible points of the unit sphere by Lemma~\ref{strip}. On an open base cell valid at $\OT$ we thus have a fixed nonempty list of levels $c_l^{\rm in}$ and
\[
           \min_l|f_{\rm in}-c_l^{\rm in}|\le C s^2g_{\rm in}.
\]
For each separating gap all the ratios $(c_l^{\rm in}-c_k)/\Delta$ have extended limits at $\OT$ by Lemma~\ref{freeradius}. Choose $\theta_k$ in the open middle third avoiding their finite limits. By finiteness we can fix $\delta\in(0,1/12)$ so that every finite limit is more than $3\delta$ from its chosen $\theta_k$. At $\OT$ this gives $|m-c_l^{\rm in}|\ge 2\delta\Delta$ for every $k,l$, including the cases of infinite limit. Hence
\begin{equation}\label{innermargin}
 |q|<\delta\quad\Longrightarrow\quad
 \delta\Delta\le\min_l|f_{\rm in}-c_l^{\rm in}|\le C s^2g_{\rm in}.
\end{equation}

\emph{A candidate violating descent.}
Fix a pair $i>j$ and its gap from Lemma~\ref{opposite}. If descent fails, existence of a candidate with $|q|<\delta$ and $\dot q\ge0$ holds at $\OT$ by definability and Lemma~\ref{freeradius}. Select one, with $y=\iota(z)$. After a finite decomposition we work on one open cell valid at $\OT$ where the section is smooth, lies in a fixed piece $S$ and $q_0(z)=q(z,\iota(z))$ is smooth. Let $\mathcal P$ be the list of scalar entries of $\iota,q_0,L,U_1$, all bounded there, and write
\[
           \mathcal S(h')=\sum_{\varphi\in\mathcal P}|D_*\varphi[h']|,\qquad
           h_*=-G_1^{-1}(D_*m)^T .
\]
Here $D_*m$ is written as a row. By \eqref{annbounds},
$s\sum_{\varphi\in\mathcal P}\|D\varphi\|=o(1)$ and $s\|D\Delta\|\le C\Delta$ at $\OT$.

Along the section $N_*=(\mathrm{Id}-\pi)D_*\iota$, so
$|\mathcal B_*h'|+|\mathsf{B}_*h'|\le C \mathcal S(h')$ and $s\|\mathcal B_*\|+s\|\mathsf{B}_*\|=o(1)$. Differentiating $f_{\rm in}(z,\iota(z))-m(z)=\Delta q_0$ gives
\[
 D_{N_*}(f_{\rm in}-m)[h']
 =D_*(\Delta q_0)[h']-s^2\ip{P}{D_*\iota[h']}_1 .
\]
Thus, by \eqref{innermargin},
\[
 \|D_{N_*}(f_{\rm in}-m)\|
 \le \Delta\|D_*q_0\|+|q_0|\|D_*\Delta\|
          +Cs^2g_{\rm in}\|D_*\iota\|
 \le C'sg_{\rm in}.
\]
Subtracting the equation for $h_*$ from the horizontal equation, we obtain
\[
 M_{\rm eff}(h-h_*)=-D_{N_*}(f_{\rm in}-m)+s^2 \mathsf{B}_*^TT_1P
                         -(M_{\rm eff}-G_1)h_* .
\]
After division by $s$, the second term is $o(1)g_{\rm in}$ in norm and the last is bounded by
$C|D_1h_*|+Cs\|\mathcal B_*\|\,|\mathcal B_*h_*|\le C'\mathcal S(h_*)$.
Consequently
\[
                      |h-h_*|/s\le C(g_{\rm in}+\mathcal S(h_*)).
\]

The candidate and the section lifted in direction $h$ have the same base component. Subtracting their derivatives of $q$ leaves exactly
\[
 \dot q-D_*q_0[h]
    =\frac{s^2}{\Delta}\ip{P}{\xi-D_*\iota[h]}_1
    =-\frac{s^2}{\Delta}
          \big(g_{\rm in}^2+\ip{P}{\mathsf{B}_*h+D_*\iota[h]}_1\big).
\]
Since $\dot q\ge0$, divide by $s^2g_{\rm in}/\Delta>0$ and use \eqref{innermargin} to get $g_{\rm in}\le C \mathcal S(h)$. But
\[
 \mathcal S(h)\le \mathcal S(h_*)+o(1)|h-h_*|/s
       \le \mathcal S(h_*)+o(1)(g_{\rm in}+\mathcal S(h_*)).
\]
Absorption and \eqref{innermargin} therefore give
\[
       \Delta/s^2\le C \mathcal S(h_*)
                  = C\sum_{\varphi\in\mathcal P}|D\varphi[\I h_*]|.
\]

\emph{Returning to the exterior fields.}
Put $V_m=(1-\theta_k)V_k+\theta_k V_{k+1}$. Since $\I^TM_0\I=G_1$ and $\I^TM_0V_m=-(D_*m)^T$, the vector $\I h_*$ is the $M_0$-orthogonal projection of $V_m$ onto $\operatorname{im}\I$. Both $c_k$ and $c_{k+1}$ lie between $c_j$ and $c_i$. Hence \eqref{annfields} and $c_i-c_j\le N\Delta$ give $|V_m-V_i|\le C\Delta/s$. Further, $\I((V_i)_\beta)$ differs from $V_i$ only in the radial component, by $s|\Lambda_i|$ in modulus. Projecting the difference $V_m-V_i$ and using \eqref{oppositesigns}, we get
\[
        |\I h_*-V_i|\le C\big(|V_m-V_i|+s|\Lambda_i|\big)
                              \le C'\Delta/s .
\]
Replacing $\I h_*$ by $V_i$ in the sum above thus costs $o(1)\Delta/s^2$. Absorbing once more shows that $\Delta/s^2$ is controlled by $V_i$. Since $|c_i-c_j|\le N\Delta$, this implies $i\sim j$, a contradiction.
\end{proof}

\Needspace{9\baselineskip}
\begin{lem}[Continuation across the sphere]\label{continuation}
\resultbookmark{Lemma \thelem\space (Continuation across the sphere)}
Set $\rho=r/p(\beta)$. For every sufficiently large fixed $A$ and every gap fixed after Lemma~\ref{opposite}, the comparison $Q_k-\theta_k$ on $\rho\ge A$ admits a locally absolutely continuous extension $Q$ to a whole tail satisfying
\[
                          \dot Q<0\quad\text{a.e. on } |Q|<\delta .
\]
\end{lem}
\begin{proof}
\emph{Fixing the radius as a function of the base.}
Take $A>2$ large enough for the finitely many base conditions of Lemma~\ref{interior} to hold eventually at $s=Ap(\beta)$. Indeed, each holds at $\OT$, so we may test it at the lower end of $[Ap,(A+1)p]$ for every sufficiently large $A$. We need the chart and metric bounds, smoothness of $m,\Delta$ with $\Delta>0$, avoidance of the deleted images and the conclusion $\dot q<0$ for \emph{all} candidates in the band. The last condition is definable since the candidates are definable. We transfer only these fixed conditions. For example $p/s\to0$ at $\OT$ whereas $p/s=1/A$ on the chosen graph.

Write $d=Ap$, $d_0=d(\beta)$. For every nonempty lower-dimensional definable base set $Z$,
\[
                     d_0=o(\dist(\beta,Z)),
\]
since $p$ is lower and this distance is upper. Applying this to the boundaries of the preceding tests after substitution of $s=d(\beta)$ shows that they hold throughout $|\beta'-\beta|\le3d_0$ eventually. We may include the smooth domains of $C,L,d$ among the tests.

On this ball the endpoint estimates of Theorem~\ref{normalbase} give uniformly
\[
 d_0\|D\log d\|+d_0\|D^2\gamma\|+d_0\|DL\|=o(1).
\]
Indeed the distances to the finitely many endpoint sets change by at most $3d_0$, and $D\gamma,L$ are bounded. Integrating on segments gives $d(\beta')/d_0\to1$ and $D\gamma(\beta')\to0$, hence $Dd(\beta')=o(1)$. Applying the same estimates to $Dd$ on the open set where $\|Dd\|<1$ gives $d_0\|D^2d\|=o(1)$. Along $s=d(\beta')$ we have $a=Dd(\beta')$, so $U_1=JG^{-1}(Dd)^T=o(1)$ and $d_0\|D_*U_1\|=o(1)$ by differentiation.

\emph{Coverage and the two sides of the sphere.}
Consider the geometric map $\Theta_A(\beta',y)=\Theta(\beta',d(\beta'),y)$ before restricting its image to $U$. Identify $F\times E$ with the ambient space and put
\[
 \Phi_\beta(v,y)=
      \frac{\Theta_A(\beta+d_0 v,y)-C(\beta)}{d_0}
      =(v,y)+\mathcal E_\beta(v,y).
\]
On $|v|\le2$, $|y|\le3/2$ we have $\|\mathcal E_\beta\|_{C^1}=o(1)$. Indeed $K=y+o(1)$ in ambient coordinates since $L$ tends to the standard frame, and the derivative blocks are $U_0+d(\beta')D_1$ and $(d(\beta')/d_0)D_{\rm v}$ at $\beta'=\beta+d_0v$. By the estimates just proved they converge uniformly to the two coordinate inclusions. The value estimate follows also by integration from $(0,0)$ where $\Phi_\beta(0,0)=o(1)$.

For every $w\in E$ with $|w|\le5/4$ solve
\[
                \Phi_\beta(v,y)=L(\beta)w .
\]
Since $L(\beta)w=(0,w)+o(1)$ uniformly, the map $(v,y)\mapsto L(\beta)w-\mathcal E_\beta(v,y)$ is a contraction of the closed ball of radius $1/4$ about $(0,w)$ into its interior for all sufficiently late times. The fixed point $(v_\beta(w),y_\beta(w))$ therefore satisfies $|y_\beta(w)|<|w|+1/4\le3/2$. It is unique on the whole product by the derivative bound on $\mathcal E_\beta$. The implicit function theorem and uniqueness give smooth local dependence on $(\beta,w)$. Differentiating with respect to $w$ gives
\[
   \binom{D_wv_\beta}{D_wy_\beta}
       =(\mathrm{Id}+D\mathcal E_\beta)^{-1}L(\beta),
       \qquad
   \sup_{|w|\le5/4}\|D_wy_\beta(w)-\mathrm{Id}\|=o(1).
\]
If $|w|=1$, the solution is exactly $(0,w)$ because $\chi=0$. Integrate the last estimate from $w/|w|$ to $w$, using any unit vector when $w=0$. This gives
\[
                 |y_\beta(w)-w|\le o(1)\,\big||w|-1\big|.
\]
In particular $|y_\beta(w)|-1$ and $|w|-1$ have the same sign, even arbitrarily close to the sphere.

For the trajectory take
\[
          w=L(\beta)^T(x-C(\beta))/d_0,\qquad
          |w|=r/d_0=\rho/A .
\]
The equality follows from normality at the nearest point. Whenever $\rho<5A/4$, put $\widetilde\beta=\beta+d_0v_\beta(w)$, $y=y_\beta(w)$. These functions are locally absolutely continuous, including at $r=0$, since $\beta$ depends smoothly on $x$ locally and the local inverses agree by uniqueness. We have $x=\Theta_A(\widetilde\beta,y)\in U$ and $|\widetilde\beta-\beta|<3d_0$. Thus the transferred tests apply, and $\rho<A$ is equivalent to $|y|<1$ on this neighborhood.

\emph{Matching and differentiation.}
For $\rho<A$ set
\[
 Q=Q_{\rm in}
   =\frac{f(x)-m(\widetilde\beta,d(\widetilde\beta))}
                 {\Delta(\widetilde\beta,d(\widetilde\beta))}.
\]
For $\rho\ge A$ set $Q=Q_{\rm out}=Q_k-\theta_k$, using the exterior levels at $(\beta,r)$. At $\rho=A$ we have $\widetilde\beta=\beta$ and $d(\beta)=r$, so the two expressions agree. In particular the inner cut uses the radius prescribed by the \emph{shifted} base, even at times when $r=0$.

Near each time with $\rho=A$, both formulas extend locally absolutely continuously, the exterior one by Lemma~\ref{strip} since $A>2$. Write $Q_{\rm dif}=Q_{\rm in}-Q_{\rm out}$. Then $Q-Q_{\rm out}$ equals $Q_{\rm dif}$ on $\rho<A$ and zero elsewhere. Its increment in modulus on any nearby compact interval $[t_1,t_2]$ is bounded by $\int_{t_1}^{t_2}|Q_{\rm dif}'|\dd t$. Indeed if just one endpoint is inside, split at a contact where $Q_{\rm dif}=0$. This proves local absolute continuity without any restriction on the contact set.

On $\rho<A$ the base derivative of the lift is $\I\dot{\widetilde\beta}$ since $s=d(\widetilde\beta)$. At almost every visit to a piece the velocity is tangent by difference quotients along returns, hence is the interior candidate by \eqref{pair} and the restricted equations. Lemma~\ref{interior} gives the assertion there. At almost every time with $\rho=A$ the derivatives of $Q$ and $Q_{\rm out}$ agree, again by returns. On $\rho\ge A$ the exterior lift satisfies its candidate equations almost everywhere, and $|Q|<\delta$ implies $1/4\le Q_k\le3/4$. Thus Lemma~\ref{order} gives the desired strict inequality on the rest of the tail.
\end{proof}

\Needspace{9\baselineskip}
\begin{prop}[A bounded comparison scale]\label{comparison}
\resultbookmark{Proposition \thethm\space (A bounded comparison scale)}
Under the assumptions of Corollary~\ref{angscale} there exists a positive definable scale $q$ such that
\[
                        0<\limsup R/q(b)<+\infty .
\]
\end{prop}
\begin{proof}
Suppose the conclusion fails. By Corollary~\ref{angscale}, $r=(1+o(1))R$ and $q(\beta)/q(b)\to1$ for every scale $q$, so \eqref{dichotomy} holds. Fix $p$ from Lemma~\ref{strip}, write $\rho=r/p(\beta)$ and take the cuts of Lemma~\ref{interior}.

We specify the order of the choices. Take $A>\max(2,\liminf\rho)$ so large that Lemma~\ref{continuation} applies simultaneously to every pair of Lemma~\ref{opposite}. Increase $A$ if necessary so that for each fixed $B>A$, on a tail depending on $B$, the whole band $Ap\le s\le Bp$ lies in $W$ of Lemma~\ref{classbound}, satisfies $|a|\le1$ and has the prescribed signs of all $\Lambda_i$. This uses only finitely many sets in $\OT$. With $A$ fixed, use the common bound $C_1$ of that lemma and choose $B>A$ with
\[
                               \log(B/A)>2NC_1 .
\]
Now take a tail for this $B$ and for the finitely many continued comparisons. Lemmas~\ref{strip} and~\ref{order} give \eqref{descend} for every separating gap throughout the exterior $r\ge Ap$, including $r>Bp$.

The function $\rho$ is continuous on this tail and $\liminf\rho<A<B<\limsup\rho$. Hence there are infinitely many disjoint excursions $[u,v]$ with $\rho(u)=\rho(v)=A$, $\rho>A$ on $(u,v)$ and $\max_{[u,v]}\rho\ge B$. Indeed one may take components of $\{\rho>A\}$ containing successive visits above $B$ separated by visits below $A$. On each excursion the cuts are strictly ordered and $Q_k-\theta_k$ is locally absolutely continuous. Its derivative is strictly negative almost everywhere in $|Q_k-\theta_k|<1/12$ by \eqref{descend}. By Lemma~\ref{crossing} each cut is met at most once and only downwards. Thus the classes are visited in decreasing order, each on at most one interval, with only the cut times shared.

Let $u'$ and $v'$ be the first and last times in $[u,v]$ at which $\rho=B$. On both $[u,u']$ and $[v',v]$ we have $A\le\rho\le B$. In class $i$, almost everywhere on these passages,
\[
 \left|\frac{d}{dt}\log\rho-\Lambda_i\right|
 =\big|(\dot r-(V_i)_s)/r-\ell[\dot\beta-(V_i)_\beta]\big|
 \le (1+|a|)E_i\le 2E_i .
\]
If all classes visited for a positive time on $[u,u']$ had $\Lambda_i\le0$, integration over at most $N$ class intervals and \eqref{classcost} would give $\log(B/A)\le2NC_1$. Thus some class $i$ visited on an interval of positive length has $\Lambda_i>0$. Integrating $-\frac{d}{dt}\log\rho$ on $[v',v]$ in the same way gives a class $j$ visited for positive time with $\Lambda_j<0$. These signs are fixed throughout the band, so $i\ne j$. The order on the whole excursion gives $i>j$.

Since there are only finitely many pairs, the same pair occurs on two distinct excursions. Its gap from Lemma~\ref{opposite} lies between the two classes. Choose a time in class $j$ on the first return passage and a later time in class $i$ on the second outward passage, both away from the cuts. The function $Q$ of Lemma~\ref{continuation} for that gap is negative at the first time and positive at the second. It is locally absolutely continuous throughout the intervening interval, including any visits to $r=0$, with $\dot Q<0$ almost everywhere on $|Q|<\delta$. This contradicts Lemma~\ref{crossing}.
\end{proof}

\Needspace{32\baselineskip}
\phantomsection\label{twoscales}
\resultbookmark{Example (Two normal scales in dimension three)}
\begin{exmp}[Two normal scales in $\R^3$]
Consider the straight axis $C(\beta)=(\beta,0,0)$ and the potential
\[
 f(\beta,u,v)=\frac{\beta^4}{4}+
       \frac{\beta^6u}{\beta^6+u^2+v^2},\qquad \beta>0 .
\]
We illustrate the exterior calculations with $\beta\to0^+$ and the free
radius $s$, without assuming an unstable trajectory. Put
$(u,v)=sy$, $|y|=1$, and write
\[
 f_{\rm ext}=\beta^4/4+\varpi y_1,\qquad
 \varpi=\frac{\beta^6s}{\beta^6+s^2}.
\]
The angular amplitude $\varpi$ is maximal at $s=\beta^3$. At the larger
scale $p=\beta^2$, writing $s=\lambda p$, we have
\[
       \varpi/s^2=\frac{1}{\lambda(\beta^2+\lambda^2)}.
\]
Thus for each fixed $\lambda>0$ the coefficient of the angular velocity
tends to $\lambda^{-3}$. We use $\OT$ with this $p$ and with $\beta\to0^+$
in place of the time limit. The proof of Lemma~\ref{freeradius} uses here only the stability of $\beta$ and $p=o(\dist(\beta,Z))$ for each nonempty finite $Z$, which holds since $p=o(\beta)$. In particular a bound tending to zero uniformly for $\lambda$ in each fixed $[A,B]$ tends to zero at $\OT$.

On the circle $g=(\varpi/s^2)\sqrt{1-y_1^2}$. Its infimum on each level
is this same value. It is monotone on either side of $y_1=0$,
and we may select $y_2=\sqrt{1-y_1^2}$ there. Hence the construction
of Lemma~\ref{levels} allows us to take the three levels
$c_i=\beta^4/4+i\varpi$, $i=-1,0,1$. They form three distinct classes.
Indeed, putting $a_0=s^2/(\beta^6+s^2)$, one has
\[
 \varpi_s=(1-2a_0)\varpi/s,\qquad \varpi_\beta=6a_0\varpi/\beta.
\]
At $\OT$ we have $s/\beta=o(1)$ and
$\beta^3/(\varpi/s)=\beta(\beta^2+\lambda^2)=o(1)$.
Thus $|V_i|=O(\varpi/s)$, and every bounded definable $P$ satisfies
$|DP\,V_i|=o(\varpi/s^2)$ by~\eqref{annbounds}. This excludes control
of even one gap divided by $s^2$.

The base metric is $M_0=\mathrm{Id}$. Hence
\[
 V_i=(-\beta^3-i\varpi_\beta,-i\varpi_s),\qquad
 \Lambda_i=2\beta^2+i\frac{\varpi}{s^2}
       \left(2a_0-1+12a_0\frac{s^2}{\beta^2}\right)
\]
since $p'/p=2/\beta$. We have $a_0\to1$ and $\beta^2=o(\varpi/s^2)$ at $\OT$,
so $\Lambda_{-1}<0<\Lambda_0<\Lambda_1$.
The two normalized gaps are $Q_{-1}=1+y_1$ and $Q_0=y_1$.
For instance, cutting the exterior gaps at their midpoints gives
\[
\begin{array}{c|c|c|c}
 i & c_i & \text{range in }y_1 & \operatorname{sign}\Lambda_i
 \\ \hline
  1 & \beta^4/4+\varpi & [1/2,1] & +\\
  0 & \beta^4/4   & [-1/2,1/2] & +\\
 -1 & \beta^4/4-\varpi & [-1,-1/2] & -
\end{array}
\]
The sign in the last column concerns the representative. Indeed the actual
base velocity is $(-\beta^3-y_1\varpi_\beta,-y_1\varpi_s)$, so the derivative of
$\log(s/p)$ is given by the formula for $\Lambda_i$ with $y_1$ in place
of $i$. It can change sign within the middle range. On the other hand
$\dot y_1=-(\varpi/s^2)(1-y_1^2)$, so both cuts are crossed only downwards.
Thus the ordering of the classes and the estimate of the radial motion
within each class have distinct roles.
\end{exmp}

\Needspace{15\baselineskip}
\section{Some consequences of the nonoscillation property}\label{consequences}

Let us come back to the question raised at the beginning of the paper. We retain the notation and assumptions of Theorem~\ref{polymain}.

\Needspace{9\baselineskip}
\begin{cor}[Identification of the active functions]\label{active}
\resultbookmark{Corollary \thethm\space (Identification of the active functions)}
Let $f=\max\{f_1,\ldots,f_m\}$, where the $f_i$ are definable functions of class $C^1$. For any solution $x$ of \eqref{G} or \eqref{D}, there exists a finite partition of $I$ into intervals and points on each of which the set
\[
             \{i\in\{1,\ldots,m\}:f_i(x(t))=f(x(t))\}
\]
is constant.
\end{cor}
\begin{proof}
Apply Theorem~\ref{polymain} successively to the sets $\{f=f_i\}$, $i=1,\ldots,m$, and take a common refinement of the corresponding partitions of $I$.
\end{proof}

\begin{rem}
Several functions may remain active on a whole interval. On a manifold $M$ on which the active set is constant, all the active functions coincide with $f$ and hence have the same gradient relative to $M$. Of course an arbitrary choice of an index among the active ones may change infinitely often.
\end{rem}

Observe that the minimal norm selection in Lemma~\ref{energy} need not be continuous. Moreover, the speed may tend to zero, in which case a bound on the variation of the velocity gives little information on that of the unit tangent.

\Needspace{12\baselineskip}
\begin{cor}[Bounded variation of the velocity]\label{velocity}
\resultbookmark{Corollary \thethm\space (Bounded variation of the velocity)}
The mapping $t\mapsto V(x(t))$ has bounded variation on every compact subinterval of $I$. If $\dot x$ is essentially bounded on $I$, the same conclusion holds on $I$. Moreover, the sum of the lengths of the curves
\[
                    t\longmapsto\frac{\dot x(t)}{|\dot x(t)|}
\]
over the nonconstant arcs of Corollary~\ref{arcs} is finite, even if $I$ is unbounded.
\end{cor}
\begin{proof}
Let $H:U\to\R$ be definable. We claim that $H\circ x$ is piecewise monotone. To see this take a finite decomposition into manifolds $M$ on which $H,V$ are smooth. Apply Theorem~\ref{polymain} to these manifolds, to the subsets where $V$ is tangent to $M$, and on the latter to the three sets corresponding to the signs of $d(H|_M)[V]$. On each open interval of the resulting partition, $\dot x=V(x)$ almost everywhere, hence everywhere by continuity. The derivative of $H\circ x$ is thus either identically zero or of constant strict sign, as asserted.

It follows in particular that every bounded definable mapping with values in a Euclidean space has bounded variation along $x$. Indeed it suffices to add the variations of its coordinates on the above intervals, taking into account the finitely many junctions. For $V$ we use local boundedness on the compact image of each compact subinterval. If $|\dot x|$ is essentially bounded on $I$, the same bound holds for $|V(x)|$ on the open intervals by continuity, leaving only finitely many additional values to consider.

For the last assertion apply the preceding argument to the bounded definable mapping equal to $V/|V|$ when $V\ne0$ and to zero otherwise. On each nonconstant arc it coincides with the unit tangent except possibly at finitely many points. At these points the tangent is recovered by continuity.
\end{proof}

\Needspace{11\baselineskip}
\begin{cor}[Acceleration of a subgradient curve]\label{acceleration}
\resultbookmark{Corollary \thethm\space (Acceleration of a subgradient curve)}
Let $t_1,\ldots,t_m$ be the interior junctions of the arcs obtained in Corollary~\ref{arcs} with $k=2$. In the sense of distributions on $\operatorname{int}I$, we have
\[
       D_t^2x=a(t)\dd t+
            \sum_{j=1}^m\big(\dot x(t_j+)-\dot x(t_j-)\big)\delta_{t_j},
        \qquad a\in L^1_{\rm loc}(\operatorname{int} I,\R^n).
\]
\end{cor}
\begin{proof}
By Corollary~\ref{velocity} the one-sided velocities exist at each junction and the classical acceleration is integrable up to it on either side. An integration by parts on each arc gives the formula, with $a=\ddot x$ almost everywhere.
\end{proof}

For instance, in \eqref{departure} the singular part of the acceleration is precisely $(1,0,0)\delta_a+(0,1,0)\delta_b$. The first atom corresponds to the arrival on the axis and the second one to the departure from it.

One may ask whether the number of connected components in Theorem~\ref{polymain} can be bounded independently of the set $S$, when the latter varies in a definable family. We have the following result.

\Needspace{10\baselineskip}
\begin{cor}[Uniformity with respect to a definable family]\label{uniform}
\resultbookmark{Corollary \thethm\space (Uniformity with respect to a definable family)}
Fix a trajectory $x$ and let $E\subset\R^n\times\R^k$ be definable. There exists an integer $N(x,E)$ such that, for every $u\in\R^k$, the set
\[
                    \{t\in I:(x(t),u)\in E\}
\]
has at most $N(x,E)$ connected components.
\end{cor}
\begin{proof}
We may replace $E$ by $E\cap(U\times\R^k)$. We argue by induction on $k$, the case $k=0$ being Theorem~\ref{polymain}. Write $u=(u',a)$ and take a cylindrical decomposition of $U\times\R^k$ adapted to $E$ with respect to the last variable $a$. The functions defining its graphs and bands are of the form $h(q,u')$ and may be assumed smooth on their respective base cells.

Apply the induction hypothesis to these cells, to the sets where $(V(q),0)$ is tangent to the cell, and there to the signs of $dh(q,u')[V(q),0]$. For fixed $u'$ this yields a partition of $I$ whose cardinality is bounded independently of $u'$. Indeed a subset of the line with $m$ connected components has at most $2m$ boundary points. On each open interval of the partition $(\dot x,0)$ is tangent to the cell almost everywhere. Hence $t\mapsto h(x(t),u')$ is locally absolutely continuous and monotone, by Lemma~\ref{energy}. Comparison with $a$ gives at most three intervals, possibly empty or reduced to a point. The finite family of these comparisons determines membership in $E$, which completes the induction.
\end{proof}

Thus, for a given curve, one and the same bound is valid for all affine hyperplanes. No uniformity with respect to the initial condition or to the choice of a solution is asserted here.

\Needspace{14\baselineskip}
We conclude by pointing out the following consequence in the analytic case, corresponding to the finiteness conjecture of Moussu and Kurdyka (see \cite[p.~768]{KMP}).

\begin{cor}[Analytic gradient curves]\label{analytic}
\resultbookmark{Corollary \thethm\space (Analytic gradient curves)}
Let $U$ be an open subset of $\R^n$ and $f:U\to\R$ a real analytic function. Let $x:[0,+\infty)\to U$ be a gradient curve of $f$ converging to a point of $U$. Then $x([0,+\infty))\cap S$ has finitely many connected components for every subanalytic subset $S$ of $U$.
\end{cor}
\begin{proof}
On an open box about the limit point with compact closure in $U$, both $f$ and $S$ are definable after restriction in the polynomially bounded structure $\R_{\rm an}$. We may therefore apply Theorem~\ref{polymain} to a tail of $x$, replacing $f$ by $-f$ if necessary. By compactness the remaining time interval can be covered by finitely many intervals each mapped into such a box. The same argument applies to each of them.
\end{proof}

\Needspace{7\baselineskip}
\begin{rem}
It would be interesting to know whether Theorem~\ref{polymain} remains true in an arbitrary o-minimal structure. Polynomial boundedness enters the coordinate estimate for positive functions at the end of Theorem~\ref{normalbase}. In Section~\ref{normalangular} the second inequality of \eqref{angslow} is used both for the selected difference in Lemma~\ref{baseestimate} and for $|\nabla\Delta|\le C\Delta/d$ in the proof of Theorem~\ref{angletube}. Corollary~\ref{fixed} verifies it by a growth argument. The same coordinate estimate enters the change of base in Corollary~\ref{angscale}, the rescaling in Theorem~\ref{bend} and the estimates for the free radius and the gaps in Section~\ref{annulus}. For instance, in a structure defining the exponential, the function $p(s)=e^{-1/s}$, $s>0$, satisfies $s\,p'(s)/p(s)=1/s$, which is unbounded near zero.
\end{rem}

\clearpage
\appendix
\section{The Lean formalization}\label{formal}
\newcommand{\leanm}{\ensuremath{{}^{\mathrm{m}}}}
\newcommand{\leanf}{\ensuremath{{}^{\mathrm{f}}}}
\newcommand{\leaninv}{\ensuremath{{}^{-1}}}
\newcommand{\leanid}[1]{{\ttfamily\detokenize{#1}}}

\noindent\textit{Theorem~\ref{polymain}.}
Here are the two declarations in \leanid{Nonoscillation/Main.lean}, with their common variables and without their proof terms. The letter \leanid{S} denotes the structure and \leanid{H} the test set. In particular \leanid{H} is definable in the same structure as the data. There is no definability hypothesis on \leanid{x}.

{\fontsize{9.4}{11.6}\selectfont
\begin{alltt}
variable \{S : OMinStructure\} \{n : \(\mathbb{N}\)\} \{U : Set (Rn n)\} \{f : Rn n \(\to\) \(\mathbb{R}\)\}
    \{D : Rn n \(\to\) Set (Rn n)\} \{I : Set \(\mathbb{R}\)\} \{x : \(\mathbb{R}\) \(\to\) Rn n\}

theorem clarke_nonoscillation
    (hS : IsPolynomiallyBounded S) (ho : IsOpen U) (hu : S.Definable U)
    (hf : S.DefinableMap U f) (hl : LocallyLipschitzOn U f)
    (hi : OrdConnected I) (hm : MapsTo x I U)
    (hx : \(\forall\) a \(\in\) I, \(\forall\) b \(\in\) I, a \(\le\) b \(\to\) AbsolutelyContinuousOnInterval x a b \(\wedge\)
      \(\forall\)\leanm{} t \(\partial\)volume.restrict (uIcc a b), -deriv x t \(\in\) convexHull \(\mathbb{R}\)
        \{v | (x t, v) \(\in\) closure \{p : Rn n \(\times\) Rn n |
          DifferentiableAt \(\mathbb{R}\) f p.1 \(\wedge\) p.2 = coordinateGradient f p.1\}\})
    (H : Set (Rn n)) (hH : S.Definable H) :
    IsFiniteUnionOfIntervalsAndPoints (I \(\cap\) x \leaninv{}' H) \(\wedge\)
      (connectedComponentIn (x '' I \(\cap\) H) '' (x '' I \(\cap\) H)).Finite

theorem conservative_nonoscillation
    (hS : IsPolynomiallyBounded S) (ho : IsOpen U) (hu : S.Definable U)
    (hf : S.DefinableMap U f) (hl : LocallyLipschitzOn U f)
    (hd : DefinableSetOf S.Definable \{p : Rn n \(\times\) Rn n | p.1 \(\in\) U \(\wedge\) p.2 \(\in\) D p.1\})
    (hc : IsClosed \{p : U \(\times\) Rn n | p.2 \(\in\) D p.1\}) (hn : \(\forall\) q \(\in\) U, (D q).Nonempty)
    (hb : \(\forall\) q \(\in\) U, \(\exists\) M : \(\mathbb{R}\), 0 \(\le\) M \(\wedge\) \(\forall\)\leanf{} y in \(\mathcal{N}\)[U] q, \(\forall\) v \(\in\) D y, \(\Vert\)v\(\Vert\) \(\le\) M)
    (hr : \(\forall\) (\(\gamma\) : \(\mathbb{R}\) \(\to\) Rn n) (a b : \(\mathbb{R}\)), AbsolutelyContinuousOnInterval \(\gamma\) a b \(\to\)
      MapsTo \(\gamma\) (uIcc a b) U \(\to\) \(\forall\)\leanm{} t \(\partial\)volume.restrict (uIcc a b), \(\forall\) v \(\in\) D (\(\gamma\) t),
        HasDerivAt (fun s => f (\(\gamma\) s)) (dotProduct v (deriv \(\gamma\) t)) t)
    (hi : OrdConnected I) (hm : MapsTo x I U)
    (hx : \(\forall\) a \(\in\) I, \(\forall\) b \(\in\) I, a \(\le\) b \(\to\) AbsolutelyContinuousOnInterval x a b \(\wedge\)
      \(\forall\)\leanm{} t \(\partial\)volume.restrict (uIcc a b), -deriv x t \(\in\) convexHull \(\mathbb{R}\) (D (x t)))
    (H : Set (Rn n)) (hH : S.Definable H) :
    IsFiniteUnionOfIntervalsAndPoints (I \(\cap\) x \leaninv{}' H) \(\wedge\)
      (connectedComponentIn (x '' I \(\cap\) H) '' (x '' I \(\cap\) H)).Finite
\end{alltt}
}

\noindent
The notation \leanid{U} in the product in \leanid{hc} denotes the subtype of points of $U$. This gives relative closedness. In \leanid{hr} the quantifier over $v$ follows the almost everywhere quantifier. In \leanid{hx}, $[a,b]$ ranges over the compact subintervals of $I$, which is order convex. Only the values of $x$ on $I$ matter, since the endpoints of each $[a,b]$ are negligible. Since $U$ is open, closing the gradient graph in the ambient space gives the same fibers over $U$ as relative closure.

The last line of each statement takes the image of the tested orbit under the map sending a point to its connected component in that orbit. The components form a finite set. The preceding line permits finite unions of open intervals, rays, the whole line and singletons, including the empty union. The correspondence of components in Lemma~\ref{energy} holds for arbitrary tests.

\smallskip
\noindent\textit{Notation.}
The expression \leanid{MapsTo x I U} means $x(I)\subset U$.
The symbols $\forall^{\mathrm m}$ and $\forall^{\mathrm f}$ read \emph{almost everywhere} for a measure and \emph{eventually} for a filter. In \leanid{hb} the filter is that of neighborhoods relative to $U$. The set \leanid{uIcc a b} is the closed interval with endpoints $a,b$ in either order. The formal statements also cover $n=0$.

\clearpage
\subsection{Definitions and hypotheses}

\noindent\textit{The structure.}
In LeanOMIN, \leanid{Rn n} is \leanid{Fin n} $\to\R$. The structure \leanid{OMinStructure} specifies a predicate \leanid{Definable} on subsets of these spaces in every dimension. Its fields encode Boolean operations, products, projections, permutations, real parameters, order and field operations, together with elementary consequences such as closure under composition. The one-dimensional condition says that every infinite definable subset of the line contains an open interval. The full list of fields is printed by \leanid{Statements.lean}.

For a set in a product space, \leanid{DefinableSetOf} applies this predicate after encoding the coordinates. Thus \leanid{S.DefinableMap U f} abbreviates \leanid{DefinableMapOf S.Definable U f} and tests the graph over $U$. Polynomial boundedness is stated on the positive ray. Its equivalence to the convention of Section~\ref{statement} is \leanid{ray_iff_total}.
{\fontsize{9.4}{11.6}\selectfont
\begin{alltt}
def rawGraph \{\(\alpha\) \(\beta\) : Type*\} (A : Set \(\alpha\)) (f : \(\alpha\) \(\to\) \(\beta\)) : Set (\(\alpha\) \(\times\) \(\beta\)) :=
  \{p | p.1 \(\in\) A \(\wedge\) p.2 = f p.1\}
def DefinableMapOf
    (Def : \(\forall\) \{n : \(\mathbb{N}\)\}, Set (Rn n) \(\to\) Prop) \{\(\alpha\) \(\beta\) : Type*\}
    [RnEncoding \(\alpha\)] [RnEncoding \(\beta\)] (A : Set \(\alpha\)) (f : \(\alpha\) \(\to\) \(\beta\)) : Prop :=
  DefinableSetOf Def (rawGraph A f)

def IsPolynomiallyBounded (S : OMinStructure) : Prop :=
  \(\forall\) g : \(\mathbb{R}\) \(\to\) \(\mathbb{R}\), S.DefinableMap (Ioi (0 : \(\mathbb{R}\))) g \(\to\)
    \(\exists\) k : \(\mathbb{N}\), \(\forall\)\leanf{} t : \(\mathbb{R}\) in atTop, |g t| \(\le\) t \textasciicircum{} k
\end{alltt}
}
\noindent\textit{The gradient and the inclusion.}
The product norm on coordinates is the maximum norm, equivalent to the Euclidean norm for local Lipschitz continuity, absolute continuity and local boundedness. The pairing in \eqref{chain} is the Euclidean scalar product. The coefficients of the derivative in the coordinate basis give the Euclidean gradient.
{\fontsize{9.4}{11.6}\selectfont
\begin{alltt}
def classicalGradientGraph (f : Rn n \(\to\) \(\mathbb{R}\)) : Set (Rn n \(\times\) Rn n) :=
  rawGraph \{x | DifferentiableAt \(\mathbb{R}\) f x\} (coordinateGradient f)
def gradientLimitField (f : Rn n \(\to\) \(\mathbb{R}\)) (x : Rn n) : Set (Rn n) :=
  \{v | (x, v) \(\in\) closure (classicalGradientGraph f)\}
def clarkeSubdifferential (f : Rn n \(\to\) \(\mathbb{R}\)) (x : Rn n) : Set (Rn n) :=
  convexHull \(\mathbb{R}\) (gradientLimitField f x)

def IsClarkeTrajectoryOn (f : Rn n \(\to\) \(\mathbb{R}\))
    (x : \(\mathbb{R}\) \(\to\) Rn n) (a b : \(\mathbb{R}\)) : Prop :=
  AbsolutelyContinuousOnInterval x a b \(\wedge\)
    \(\forall\)\leanm{} t \(\partial\)volume.restrict (uIcc a b), -deriv x t \(\in\) clarkeSubdifferential f (x t)
def IsConservativeTrajectoryOn (D : Rn n \(\to\) Set (Rn n))
    (\(\gamma\) : \(\mathbb{R}\) \(\to\) Rn n) (a b : \(\mathbb{R}\)) : Prop :=
  AbsolutelyContinuousOnInterval \(\gamma\) a b \(\wedge\)
    \(\forall\)\leanm{} t \(\partial\)volume.restrict (uIcc a b), -deriv \(\gamma\) t \(\in\) convexHull \(\mathbb{R}\) (D (\(\gamma\) t))
\end{alltt}
}
\noindent\textit{Background results.}
LeanOMIN proves $C^k$ cell decomposition and piecewise $C^k$ regularity for each finite $k$ (\leanid{hasSmoothCellDecomposition}, \leanid{hasSmoothPiecewiseContDiff}). For Theorem~\ref{normalbase} the project proves the consequence of \cite[Theorem~1.2]{KP} used here. The declaration \leanid{hasUniformNormalHeightQuasiconvexCover} gives a finite definable cover with a common length bound for absolutely continuous paths in each piece. For a fixed structure the constant depends only on dimension. Neither disjointness nor definability of the paths is needed.

For \eqref{D}, \eqref{chain} is a hypothesis. For \eqref{G} the project proves the requisite chain rule of \cite{BP} for limits of gradients on an open set (\leanid{hasConservativeChainRuleOn_gradientLimitField}) and passes to convex hulls. Mathlib's \leanid{ODE_solution_unique_of_eventually} is used in Corollary~\ref{arcs} to compare a smooth arc with a constant solution. Uniqueness of solutions of the inclusion is never assumed.

\clearpage
\subsection{Correspondence with the proof}

The right column gives declaration names, omitting namespace prefixes. For a proof divided among several declarations we indicate where to find the corresponding argument. The accompanying \leanid{README.md} links the principal results to their source files.

\medskip
{\small\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.16}
\noindent\begin{tabular}{@{}l@{\hspace{6mm}}l@{}}
\hline
\textit{Statement}&\textit{Lean declaration}\\
\hline
Theorem~\ref{polymain} & \leanid{clarke_nonoscillation}, \leanid{conservative_nonoscillation}\\
Lemma~\ref{energy} & \leanid{relative_velocity}, \leanid{energy_drop}, \leanid{components}\\
Lemma~\ref{pairing} & \leanid{relative_projection_decomposition}\\
Corollary~\ref{arcs} & \leanid{smooth_gradient_arcs}, \leanid{clarke_smooth_gradient_arcs}\\
Lemma~\ref{ends} & \leanid{exists_uniform_ballLength_bound_of_relative_definable}\\
Lemma~\ref{crossing} & \leanid{no_upward_crossing}, \leanid{no_repeated_zero_of_deriv_neg_in_band}\\
Theorem~\ref{normalbase} & \leanid{exists_limitingNormal_fixed_graph}\\
Theorem~\ref{angletube} & \leanid{angular_convergence_at_tube_end}\\
Lemma~\ref{velocities} & \leanid{ae_spherical_velocity_identities}\\
Lemma~\ref{baseestimate} & \leanid{eventually_uniform_angular_normal_operator}\\
 & \leanid{exists_controlled_weighted_base_velocity_error}\\
Lemma~\ref{levels} & \leanid{exists_eventually_smooth_angular_moving_markers_with_closure}\\
Lemma~\ref{midpoint} & \leanid{exists_closed_midpoint_controls}\\
Lemma~\ref{primitive} & \leanid{exists_eventually_angular_exterior_clipping}\\
Lemma~\ref{intervalestimate} & \leanid{exists_uniform_angular_integral}\\
Corollary~\ref{fixed} & \leanid{limiting_secant_of_conservative_end}\\
 & \leanid{limiting_secant_of_escaping_conservative_end}\\
Corollary~\ref{angscale} & \leanid{exists_cofinal_graph_residual_scale_with_asymptotics}\\
Theorem~\ref{bend} & \leanid{tendsto_graph_bounded_rescaling}\\
Lemma~\ref{strip} & \leanid{exists_exterior_strip}, \leanid{exists_exterior_tests}\\
Lemma~\ref{freeradius} & \leanid{annulus_decision}, \leanid{annulusFilter_angular_slow_derivatives}\\
Lemma~\ref{order} & \leanid{order_of_classes}, \leanid{exterior_candidate_descent}\\
Lemma~\ref{classbound} & \leanid{enlarged_budget}, \leanid{class_integral_le}\\
Lemma~\ref{opposite} & \leanid{exists_dominant_boundary_reference_and_rates}\\
Lemma~\ref{interior} & \leanid{interior_descent}\\
Lemma~\ref{continuation} & \leanid{continuation_for_each_gap}, \leanid{continuations_of_downGuard}\\
Proposition~\ref{comparison} & \leanid{exclude_fixed_annulus_excursions}, \leanid{bounded_comparison}\\
Corollary~\ref{active} & \leanid{active_set_partition}, \leanid{clarke_active_set_partition}\\
Corollary~\ref{velocity} & \leanid{velocity_variation}, \leanid{clarke_velocity_variation}\\
Corollary~\ref{acceleration} & \leanid{acceleration_of_arcs}, \leanid{acceleration_on_partition}\\
Corollary~\ref{uniform} & \leanid{uniform_components}, \leanid{clarke_uniform_components}\\
Corollary~\ref{analytic} & \leanid{analytic_nonoscillation}\\
\hline
\end{tabular}\par}

\medskip
The proof in Section~\ref{normalangular} treats spheres and balls together. Lean separates the spherical estimates from the estimates for a variable fiber metric. In particular the construction in Lemma~\ref{primitive}, its differential inequalities and their application on intervals are separate statements. Lemmas~\ref{levels} and~\ref{strip} use cells where the formal proof retains the required open sets or the truth of finitely many tests. In Section~\ref{annulus} only the existence of a suitable gap for each opposite pair is retained. The calculation of the two normal scales on page~\pageref{twoscales} is illustrative and has no corresponding Lean declaration.

\clearpage
\subsection{Checking the statements and their dependencies}

\noindent\textit{Source.}
\url{https://github.com/tonysf/nonsmooth-nonoscillation}\par
\noindent The Lean proofs and verification scripts use the following versions.
\begin{center}
\begin{tabular}{@{}ll@{}}
Lean & \leanid{v4.30.0-rc1}\\
Mathlib & \leanid{f8770bc8b055a6978d119315c739292baf4251cc}\\
LeanOMIN & \leanid{6fb90e5603beecaef84069b7a5d9f5253d67fdae}
\end{tabular}
\end{center}
The toolchain and dependency revisions are fixed by \leanid{lean-toolchain} and \leanid{lake-manifest.json}. Run the following commands from the project root.
{\small
\begin{verbatim}
lake build
lake env lean scripts/Statements.lean
lake env lean scripts/CheckDependencies.lean
lake env lean scripts/CheckAxioms.lean
\end{verbatim}
}
\noindent\textit{Statements.}
The first check derives the two assertions of Theorem~\ref{polymain} using the growth condition on the whole line and the trajectory predicates above. It prints the underlying statements and definitions. In the namespace \leanid{LeanOMIN.Optimization.Nonoscillation} the following commands give the transitive axiom dependencies.
{\small
\begin{verbatim}
#print axioms clarke_nonoscillation
#print axioms conservative_nonoscillation
#print axioms analytic_nonoscillation
\end{verbatim}
}
\noindent The output, with line breaks added, is
{\small
\begin{verbatim}
'LeanOMIN.Optimization.Nonoscillation.clarke_nonoscillation'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'LeanOMIN.Optimization.Nonoscillation.conservative_nonoscillation'
  depends on axioms: [propext, Classical.choice, Quot.sound]
'LeanOMIN.Optimization.Nonoscillation.analytic_nonoscillation'
  depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}
\noindent\textit{Analytic curves.}
In Corollary~\ref{analytic}, \leanid{IsSubanalyticOn U H} requires, near each point of $U$, agreement with the projection of a relatively compact semianalytic set. The formal theorem assumes continuity at zero, either fixed sign of the classical gradient equation for $t>0$ and convergence to a point of $U$. The file \leanid{scripts/Statements.lean} also derives the assertion for locally absolutely continuous solutions satisfying the equation almost everywhere. The construction of a polynomially bounded structure containing the restricted analytic functions uses the project's proof of analytic curve selection. No such structure is supplied as a hypothesis of this corollary.

\smallskip
\noindent\textit{Proof dependencies.}
The second check traces the proof terms from all three declarations through the fixed-annulus argument of Section~\ref{annulus}. It checks that each proof uses interior descent, continuation and the exclusion of repeated excursions. The last check inspects the axiom dependencies of every declaration in both local libraries. To replay these declarations in the Lean kernel over the external imports, run
{\small
\begin{verbatim}
lake env lean --run scripts/Replay.lean
\end{verbatim}
}

\smallskip
\noindent\textit{Theorem~\ref{polymain} in Lean~4.37.}
A separate package contains both proofs. The file \leanid{Challenge.lean} states the Clarke and conservative field versions independently for comparison. The commands above refer to the original Lean~4.30.0-rc1 release.\par
\smallskip
\noindent{\small\href{https://github.com/tonysf/nonsmooth-nonoscillation-palomar/tree/1279eb33457cc4bb357de92e16a3ad78e8c25d16}{\nolinkurl{https://github.com/tonysf/nonsmooth-nonoscillation-palomar} (commit \texttt{1279eb33457c})}}\par

\end{document}